\documentclass[11pt,twoside,a4paper]{article}
\usepackage[inner=30mm,outer=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Decidability Boundaries for Unary Modal Clones over K},pdfsubject={Iteration, composition and finite frames},pdfauthor={}}
\definecolor{ink}{HTML}{213E46}
\definecolor{shade}{HTML}{EFF3F3}
\definecolor{muted}{HTML}{445861}
\makeatletter
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\quad}
\makeatother
\newcommand{\AuthorName}{Márton Hraboczki}
\newcommand{\PaperDate}{January 1, 2027}
\setlist{itemsep=2.2pt,topsep=4pt,parsep=0pt,leftmargin=1.75em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt}{6pt plus 1pt}{\itshape}{}{\bfseries}{}{.8em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{result}
\newtheorem*{opening}{Theorem A}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\K}{\mathsf K}

\newcommand{\cl}[1]{\operatorname{Cl}_{\K}(#1)}
\newcommand{\sv}{\Sigma^0_1}
\newcommand{\pv}{\Pi^0_1}
\newcommand{\expt}{\mathsf{EXPTIME}}
\newcommand{\psp}{\mathsf{PSPACE}}
\newcommand{\D}{\Diamond}
\newcommand{\B}{\Box}
\newcommand{\mem}{\mathsf{U}}
\newcommand{\fin}{\mathsf{F}}
\newcommand{\occ}{\operatorname{dep}}
\newcommand{\pre}{\operatorname{Pre}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\code}{\operatorname{code}}

\newcommand{\all}[1]{[#1]^+}
\newcommand{\some}[1]{\langle #1\rangle}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\exps}{\mathsf{EXPSPACE}}
\newcommand{\al}{\mathcal A}

\newcommand{\sx}{\mathsf S}
\newcommand{\row}{\mathsf M}
\newcommand{\ok}{\mathsf{ready}}
\newcommand{\off}{\mathsf{off}}
\newcommand{\rd}{\mathsf{read}}
\newcommand{\prp}{\mathsf{pair}}
\begin{document}
\begin{center}
{\LARGE\bfseries Decidability Boundaries for\\[-3pt]Unary Modal Clones over \(\K\)\par}
\medskip
{\large\AuthorName\par}
\vskip 4pt
{\normalsize\PaperDate\par}
\end{center}
\noindent\textbf{Abstract}\par\smallskip
\noindent No algorithm can decide whether one finitely generated modal clone
over \(\K\) is contained in another. This answers a question of
Bezhanishvili, ten Cate, Ganguly and Meier. Even for a single
formula \(f(p)\), it is undecidable whether some iterate is valid on
every Kripke frame. The problem is decidable at any one prescribed
occurrence depth and undecidable at any two. With two generators,
a second distinction emerges. Even when both read their argument
at depth one, deciding whether a common composition exists is \(\exps\)-complete,
whereas deciding whether every finite frame admits its own
composition is \(\pv\)-complete. The proofs use the dynamics of
a single operation, automata on words and tiling constructions.

\par\medskip
{\small
\noindent\textbf{AI disclosure}\par
\noindent The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.
\par\medskip
\noindent\textit{MSC 2020.} Primary 03B45. Secondary 03B25, 03D15.\par
\noindent\textit{Keywords.} Modal logic, modal clones, iteration, regular languages, finite frames.\par}

\medskip
\pdfbookmark[1]{Contents}{tocpage}
\begingroup
\begin{center}\normalfont\small CONTENTS\end{center}
\small
\makeatletter
\renewcommand{\numberline}[1]{\hb@xt@\@tempdima{#1.\hfil}}
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2.1em}}
\def\@dotsep{3.5}
\@starttoc{toc}
\makeatother
\endgroup

\newpage
\section*{Main results}
\addcontentsline{toc}{section}{Main results}
Given unary modal formulas, can we obtain the constant truth
operation \(\top\) by composing them? A \emph{uniform} witness is
a single composition that yields \(\top\) on every frame under every valuation.
A \emph{framewise} witness may depend on the finite frame, but must
work at all its worlds for every valuation. By the finite model
property, the only difference is the order of the quantifiers.

\subhead{Main theorem}
Fix \(d>0\) and \(0\le a<b\). The generators are the input.
Depth counts the modalities above an occurrence of \(p\) in each
generator. Ground subformulas are unrestricted. Each entry gives
completeness for the indicated class.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llcc@{}}
\toprule
\textbf{Generators}&\textbf{Allowed depths}&\textbf{Uniform \(\mem\)}&\textbf{Framewise \(\fin\)}\\
\midrule
One & \(0\) & \(\psp\)&\(\psp\)\\
One & \(d\) & \(\expt\)&\(\expt\)\\
One & \(a,b\) & \(\sv\)&\(\pv\)\\
\midrule
Two & \(d\) & \(\exps\)&\(\pv\)\\
Two & \(a,b\) & \(\sv\)&\(\pv\)\\
\bottomrule
\end{tabular}
\end{center}
\noindent The first three rows follow from Theorem~\ref{th:main}.
The last two follow from Theorems~\ref{th:words} and~\ref{th:mixed}
and Corollary~\ref{co:singlemix}. In both rows for two generators,
all occurrences of \(p\) may be positive. For a single positive
generator the two questions coincide and are decidable at
arbitrary depths (Section~\ref{sec:dom}).

\subhead{Why the proofs differ}
At one positive depth, a single generator lets us eliminate local types
until the process stabilizes. Two generators force us to keep track
of the order of the letters. For uniform validity we construct a
finite automaton recognizing the successful words. To refute
framewise validity, one finite frame must defeat every word.
We use the words to test successive rows of a periodic tiling
encoded by that frame.

\par\bigskip\noindent\textbf{Two routes through the proofs}\enspace
For the negative answer to the containment question, start with
Theorem~A on page~\pageref{openingproof}. Its proof uses a path
of length two to read the same bit at two successive times.
Sections~\ref{sec:one}--\ref{sec:constant} explain exactly when
such comparisons become possible for one generator.

For the separation between uniform and framewise witnesses, start
with Section~\ref{sec:words}. The automaton of Section~\ref{sec:upper}
records which local configurations a word can produce. In
Sections~\ref{sec:tests} and~\ref{sec:two}, a finite frame on which
every word fails instead encodes a periodic tiling. The short
example in Section~\ref{sec:gapexample} isolates the difference
between the quantifiers.

\newpage
\section{Can an iterate be valid?}
Bezhanishvili, ten Cate, Ganguly and Meier ask whether one can
decide containment of finitely generated modal clones over the
basic modal logic \(\K\) \cite[Question~4.9]{fragments}. We take
the left generator to be the constant truth operation and the
right generator to be a single formula \(f(p)\). Put
\(f^0(p)=p\) and \(f^{n+1}(p)=f(f^n(p))\). Then
\[
  \cl{\top}\subseteq\cl{f}
    \quad\Longleftrightarrow\quad
  \exists n\ge1\quad \K\models f^n(p).
\]
Indeed, terms are built by composition from the given operations
and projections, so every unary term here is a power. A ground
formula defines a constant unary operation with a dummy argument.
The generated clone has no free constants. On the Lindenbaum
algebra of \(\K\), equality of operations is formula equivalence,
by evaluation at free generators in one direction and uniform
substitution in the other.

\begin{opening}\label{openingproof}
It is undecidable whether some iterate of \(f(p)\) is valid over
\(\K\), even if each occurrence of \(p\) lies under either one
or two modalities.
\end{opening}

\begin{proof}
Given tiles \(T\) with horizontal and vertical adjacency relations
\(H,V\), we construct an update \(g\) for which arbitrarily long
runs with a nonempty final set exist exactly when \(T\) tiles
\(\Z^2\). The planar domino problem is undecidable
\cite[Theorem~3.5]{otto}. Since \(f(p)=\neg g(\neg p)\) satisfies
\(f^n(p)\equiv_{\K}\neg g^n(\neg p)\), this suffices.

\subhead{One bit with two arrival times}
Call a world live at time \(t\) if its bit is one then. Assign
worlds disjoint roles by ground formulas. Section~\ref{sec:basics}
gives the explicit encoding by finite paths ending at dead ends.
It realizes every prescribed labelling of a serial graph.
Write \(\some Y\theta=\D(Y\land\theta)\) and
\(\all Y\theta=\D Y\land\B(Y\to\theta)\).
All right-hand sides read the old bits.

Encode each tile by a distinct bit string of the same length.
In addition to main worlds \(M\), use two sources \(U_j,S_j\)
and a relay \(D_j\) for each bit position \(j\). The update at a
source of role \(Y\) is \(\some Yp\land\some Mp\), and at a
relay \(D_j\) it is \(\some{S_j}p\). Untyped worlds receive zero.
At a main world use the three vectors
\[
 X_j=\some{U_j}p,\qquad A_j=\some{D_j}p,\qquad
 B_j=\some{D_j}\some{S_j}p.
\]
At update time \(t\), the test \(A_j\) reads through the relays
the same source set that \(B_j\) read at time \(t-1\). Hence \(A(t)=B(t-1)\) after the
first update. This holds for arbitrary branching, since both
readings quantify existentially over exactly the same paths.

A main world receives one precisely when the following conditions hold.
\begin{enumerate}
\item \(\all M p\land\all M(\all M p)\) holds.
\item \(X=B=u\) and \(A=v\) for tile codes with \(V(v,u)\).
\item At every main successor, \(X\) is the code of some \(w\)
with \(H(u,w)\).
\end{enumerate}
The last two conditions expand by disjoining over \(u,v\) and
using \(\B(M\to\bigvee_{H(u,w)}(X=w))\) for the third.
Every argument occurrence is at depth one or two.

\subhead{Extracting squares}
Arbitrarily late live worlds give arbitrarily late live main
worlds, since a source requires a live main successor and a relay
requires a live source. Start at a main world \(x_0\) live at
time \(n\). Follow a path of main successors. The first condition
allows the path to be continued and makes every \(x_i\) with
\(j\le i\le2j\) live at time \(n-j\), by induction on \(j\).
Label position \((i,n-j)\) by the reading \(X\) there, using
only times at least one. Horizontal neighbors satisfy \(H\) by the third
condition. Vertical neighbors satisfy \(V\) by \(A(t)=B(t-1)\) and the
second condition. For \(n\ge 3m+1\), the rows \(2m\le j\le3m\)
share all columns \(3m\le i\le4m\). These squares give a plane
tiling by compactness.

\subhead{Realizing a tiling}
Conversely let \(z\) tile the plane. Take an infinite directed
main line \(x_i\), \(i\in\Z\), with all main bits one. Attach
a \(U_j\)-source and a path \(D_j,S_j\) at each \(x_i\), for each
\(j\). Each source starts its own chain of sources of the same
role. Every source points to the next source and to \(x_i\).
At time \(t\) give source number \(k\ge0\), starting with zero,
bit \(j\) of \(z_{i,t+1+k}\). Give the relay the preceding value
of its source. These assignments satisfy every update at all
integer times, since \(X=B=z_{i,t}\) and \(A=z_{i,t-1}\) at
\(x_i\). Realize the roles by the ground markers. Starting at
time zero now gives a nonempty result after every number of rounds.
\end{proof}

\subsection*{The depth boundary}
A formula uses one propositional letter, Boolean operations, truth
constants and the modalities for a single relation. We distinguish
\begin{align}
 \mem(f)&\quad\Longleftrightarrow\quad
      \exists n\ge1\quad \K\models f^n(p),\label{eq:u}\\
 \fin(f)&\quad\Longleftrightarrow\quad
      \forall F\text{ finite}\quad \exists n\ge1\quad F\models f^n(p).
      \label{eq:f}
\end{align}
Frame validity quantifies over all worlds and valuations. The
finite model property permits restricting \eqref{eq:u} to finite
frames too, provided that \(n\) remains outside the universal
quantifier. On the complex algebra of a given finite frame the
same power argument yields \eqref{eq:f} when the term may depend
on the frame.

Let \(\occ(f)\) be the set of numbers of
modal operators above individual occurrences of \(p\) in the formula
tree. Thus \(p\land\D^7\top\) has depth set \(\{0\}\). The ground
parts are unrestricted throughout. In the terminology of
\cite[p.~30, item~(3)]{fragments}, depth set \(\{0,1\}\) gives a
shallow formula, whereas uniform depth requires at most one element
in the set. We classify a single generator. A composition of several
different generators need not be a power.

\begin{theorem}[Depth classification]\label{th:main}
For every fixed nonempty finite set \(S\subseteq\N\), restrict the
input to \(\occ(f)\subseteq S\). The entries below are completeness
results. They also hold for the promise \(\occ(f)=S\).
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Allowed depths & \(\mem\) & \(\fin\) & Same answers on all inputs\\
\midrule
\(\{0\}\) & \(\psp\) & \(\psp\) & Yes\\
\(\{d\}\), \(d>0\) & \(\expt\) & \(\expt\) & Yes\\
\(|S|\ge 2\) & \(\sv\) & \(\pv\) & No\\
\bottomrule
\end{tabular}
\end{center}
For \(|S|\ge2\) the sets \(\mem\) and \(\neg\fin\) are recursively
inseparable. The set \(\fin\setminus\mem\) is \(\pv\)-complete.
For each fixed \(S\) the two-depth lower bounds persist under a
constant bound on the number of argument occurrences, by
Theorem~\ref{th:bounded} and syntactic padding.
\end{theorem}

Completeness uses polynomial many-one reductions for complexity
classes and computable many-one reductions for the arithmetical
hierarchy. Exact syntactic sets follow by adding harmless disjuncts
\(\bot\land\D^j p\) at any unused allowed depths. Ground inputs alone
give the validity problem for ground formulas. Section~\ref{sec:one}
covers this case as well. We take \(0\in\N\).

\subhead{Why the spacing might matter}
At a single positive depth, a substitution reads just one level of
an unravelling. A valuation on each successive level can record the
result of one fewer iteration. The number of relevant local types then
bounds the time required. With two positive depths one can traverse
the same path in different numbers of rounds and compare the results.
The pair \(\{0,1\}\) needs a separate proof. A stationary step leaves
the bit at the checking world itself, so it cannot store a separate
copy of an entire tile. We use successive values of this one bit to
write a word and to check it.

\subsection*{Related work}

\subhead{Nilpotency}
Under Boolean conjugation the question becomes whether one power
sends every initial set to the empty set on every frame.
Kari proved undecidability of nilpotency for one-dimensional
cellular automata by a tiling reduction \cite{kari}. Mazoyer and
Rapaport used periodic tilings for the problem of a common fixed
point attracting every circular configuration \cite{maz}. On
each fixed circle, finiteness bounds the convergence time over
all initial states if convergence holds. This is the quantifier
order in \eqref{eq:f}. For modal operations the underlying graph
may branch arbitrarily. Each world carries a single changing bit,
and all static labels must be defined by the graph itself.
The identity between the two path readings in the opening proof
is what permits this change of setting.

\subhead{Distributed automata}
Kuusisto and Reiter prove decidability of emptiness for forgetful
distributed automata and undecidability for general distributed
automata \cite{kr}. Their forgetful transition uses the messages
of immediate neighbors and a static label. Even when \(p\) has
no occurrence at depth zero, a modal update may inspect several
distances simultaneously. In particular the opening proof uses
both one and two. The type construction in Section~\ref{sec:one}
has a closer connection with their method of realizing sets of
possible states at a common time by attaching disjoint subgraphs.

\subhead{Substitution}
Tu, Ghosh, Liu and Li study a language with explicit iterative
substitution and prove undecidability of its satisfiability
problem even over finite tree models \cite[Section~6.3]{misl}.
In \eqref{eq:u} the iteration count is chosen outside the logic
and must work for all models simultaneously. For intuitionistic
propositional logic, Ruitenburg proved that the corresponding
sequence of substitutions always satisfies \(f^{n+2}\equiv f^n\)
for some \(n\) \cite{ruit}. Over \(\K\), even the powers of
\(\D p\) are pairwise distinct, as finite chains witness.

\subhead{Arity}
For unary bases of uniform occurrence depth, Theorem~\ref{th:words}
allows any finite number of generators. Two binary operations suffice
for undecidability even for shallow uniform-depth bases \cite{shallow}.

\subhead{The one-generator argument}
Section~\ref{sec:basics} gives common conventions. The decidable
cases and quantitative bounds are in Section~\ref{sec:one}.
Section~\ref{sec:dom} states the reduction criterion.
Section~\ref{sec:pos} extends Theorem~A to any two positive
depths, including the periodic case needed for \(\fin\).
Sections~\ref{sec:local}--\ref{sec:decode} treat the shallow case.
The two constructions are independent.
Section~\ref{sec:constant} gives a common refinement using a bounded
number of occurrences of the argument. Sections~\ref{sec:targets}
and \ref{sec:dyn} consider arbitrary targets, tests involving the
kernel of an operation and the periods of finite-frame dynamics.

\section{Iteration and structural labels}\label{sec:basics}
Work with the Boolean conjugate
\[
  g(p)=\neg f(\neg p),\qquad
  g^n(p)\equiv_{\K}\neg f^n(\neg p).
\]
For a frame \(F=(W,R)\), use \(g_F\) for the corresponding self-map
of \(\mathcal P(W)\). A world is \emph{live at time \(t\)} if it
belongs to \(P_t\), where \(P_{t+1}=g_F(P_t)\). A successful
exponent for \(f\) says that the corresponding power of \(g_F\) is
constantly empty. Such a power forces \(g_F(\varnothing)=\varnothing\)
by commuting it with \(g_F\). In particular all later powers also
work. Both hardness constructions have \(g(\bot)\equiv_{\K}\bot\).

\begin{lemma}[Upper bounds]\label{le:upper}
For arbitrary \(f\), the property \(\mem\) is recursively enumerable,
and the complement of \(\fin\) is recursively enumerable.
\end{lemma}
\begin{proof}
Test successive powers for validity in \(\K\). On a given finite
frame compute the successive operation tables until a table repeats.
This decides whether a successful power occurs. Enumerating finite
frames now semidecides failure of \(\fin\).
\end{proof}

\subhead{Labels}
We use names for finitely many disjoint kinds of worlds, called
roles. These names always stand for ground formulas. For
\(0\le i<m\), put
\[
 L_i=\D^i\top\land\neg\D^{i+1}\top,\qquad
 T_i=\D^{m+1}\top\land\D L_i\land
       \bigwedge_{\substack{0\le j<m\\j\ne i}}\neg\D L_j .
\]
The formulas \(T_i\) are pairwise disjoint on all frames. To realize
any labelling of a serial directed graph, attach at each vertex of
role \(i\) an extra edge to the head of a private path of length \(i\)
ending at a dead end. The old vertices have unbounded path length,
and every new vertex has height less than \(m\). Thus the roles have
exactly their prescribed interpretations. This preserves finiteness.
An update specified by cases is the disjunction of each role conjoined
with its update formula. Untyped vertices receive zero.

For a ground role \(X\) we use the test
\[
 \some X\theta=\D(X\land\theta),\qquad
 \all X\theta=\D X\land\B(X\to\theta).
\]
The second requires a nonempty set and agreement at every member.
For a word of roles, juxtaposition inside \(\some{\cdot}\) denotes
composition of the successive diamonds. For example
\(\some{XY}p=\some X\some Y p\). A superscript on a role in a word
denotes repetition.

\begin{lemma}[Changing the unit distance]\label{le:stretch}
For \(b\ge1\), replacing each modality by its \(b\)-fold iterate
multiplies the occurrence depths by \(b\) and preserves both decisions,
including the set of successful uniform exponents.
\end{lemma}
\begin{proof}
Evaluation on \(R\) after replacement equals the old evaluation on
\(R^b\). Conversely, replace each edge of any given frame by a private
path of length \(b\). The old vertices form a generated subframe of
the \(b\)-step relation with exactly the old edges. A valuation there
extends arbitrarily. This transfers witnesses against each exponent,
and a single finite counterframe against all exponents stays finite.
\end{proof}

\section{One occurrence depth}\label{sec:one}

We first describe an encoding used for the complexity lower bounds.
It works on frames with dead ends. Given \(s\) propositional letters
\(x_i\), \(1\le i\le s\), set \(M=\D^{s+2}\top\land\D L_0\).
On \(M\)-worlds translate \(x_i\) as \(\D L_i\) and translate
\(\D\theta\) as \(\D(M\land\theta^*)\), commuting with the Boolean
operations. The resulting \(\theta^*\) is ground and of polynomial
size. For any frame, the induced subframe on \(M\) with these
valuations reads the original formula correctly. Conversely, attach
a height-zero marker at every original world and a height-\(i\)
marker for each true \(x_i\). Also attach an edge to a new unmarked
loop at each original world. The loop gives unbounded height even
at old dead ends, and has no height-zero successor. Precisely the
old worlds satisfy \(M\).

\subhead{Depth zero}
Ground satisfiability is \(\psp\)-hard by the translation
\(\theta\mapsto M\land\theta^*\) and ordinary modal satisfiability
\cite[p.~30]{bv}. It belongs to \(\psp\) by the same modal upper
bound. Ground validity follows by complement. If \(p\) occurs only
at depth zero, the map at each world is a unary Boolean function
whose parameters never change. The only such function with a power
constantly zero is the constant zero function itself. Both decisions
therefore reduce to \(g\equiv_{\K}\bot\). The finite model property
justifies the framewise assertion, and ground formulas give hardness.

\subsection{An elimination algorithm}

Assume \(d>0\) and \(\occ(g)\subseteq\{d\}\).
At a world \(w\), the value of \(g(P)\) depends on \(P\) only at
the endpoints of paths of length \(d\) from \(w\). This follows by
induction on the formula. Its ground parts may see farther.

\begin{lemma}[Layers]\label{le:layers}
Write \(E=(p\leftrightarrow g(p))\). There is a model with \(g^n(p)\)
true somewhere if and only if the formula below is satisfiable.
\begin{equation}
 p\ \land\ \bigwedge_{0\le i<n}\B^{id}E .
 \label{eq:layers}
\end{equation}
\end{lemma}
\begin{proof}
Unravel a witness for \(g^n(p)\) into a rooted tree, and at level
\(id\), for \(0\le i\le n\), assign the former value of
\(g^{n-i}(p)\) to \(p\). The dependence on a single level gives
\eqref{eq:layers}. Conversely, in any witness of \eqref{eq:layers}
the value of \(p\) at distance \(id\) agrees with \(g^{n-i}(p)\).
Use downward induction from \(i=n\) and the same dependence.
\end{proof}

Let \(\Gamma\) contain all subformulas of \(E\), with boxes treated
as duals of diamonds, and let \(s=|\Gamma|\). A type is a Boolean
consistent truth assignment to \(\Gamma\). Say that \(u\) is allowed
after \(v\) if every false \(\D\chi\) at \(v\) has \(\chi\) false
at \(u\). For a set \(S\) of types let \(\pre(S)\) consist of those
\(v\) for which each true \(\D\chi\) at \(v\) has a witness among
the allowed types in \(S\). If none is required, the empty successor
set works. This operation is monotone. Iterating it from all types
downward to stability gives the realizable types \(S_0\). Indeed
all realized types survive, and at stability adding the witnessing
edges gives the truth lemma by structural induction.

Define
\begin{equation}
 S_{n+1}=\{v:v(E)=1\}\cap\pre^{\,d}(S_n).
 \label{eq:prune}
\end{equation}
One step of \(\pre\) specifies all successors by choosing allowed
witnesses and grafting their models below a new root. Thus \(S_n\)
is exactly the set of possible root types satisfying the boxed
conjuncts of \eqref{eq:layers}. These sets decrease, so after at
most \(2^s\) strict eliminations they stabilize.

\begin{proposition}[Bound and finite obstruction]\label{pr:bound}
At a single positive occurrence depth, either some exponent at most
\(2^s\) works uniformly, or a single finite frame with at most
\(d\,2^s\) worlds refutes every exponent. The decision takes
deterministic single-exponential time.
\end{proposition}
\begin{proof}
If all types with \(p\) true disappear, use Lemma~\ref{le:layers}.
Otherwise let \(S\) be the stable set. Construct a finite model
with layers indexed by \(0,\ldots,d-1\). Layer zero contains \(S\),
and layer \(i>0\) contains \(\pre^{d-i}(S)\). Choose witnessing
successors in the next layer modulo \(d\), possible also at layer
zero by \eqref{eq:prune}. Each type is realized by the truth lemma.
At every visit to layer zero, \(E\) holds. Starting with \(p\) true
there gives a witness for every \(n\) by \eqref{eq:layers}.
Each application of \(\pre\) uses polynomial time in the size of
the type table and the formula. When \(p\) occurs, \(d\) is bounded
by the input length. The ground case was treated separately.
\end{proof}

\subhead{Matching decision lower bound}
Global satisfiability over nonempty Kripke models is
\(\expt\)-complete \cite[Theorem~23]{bv}. With the ground encoding
above put
\[
  g(p)= M\land\theta^*\land\B(M\to p).
\]
A global model gives live \(M\)-worlds forever, by taking all the old
worlds initially live. In the converse direction a finite obstruction
from the proof of Proposition~\ref{pr:bound} for \(d=1\) has
\(p\leftrightarrow g(p)\) everywhere and \(p\) true somewhere.
The \(M\)-worlds reachable from that point along \(M\)-edges all
satisfy \(\theta^*\), since they all satisfy \(p\). They give a
nonempty global model of \(\theta\). Closure of \(\expt\) under
complement gives hardness. Lemma~\ref{le:stretch} covers every fixed
positive depth.

\subsection{The least successful exponent can be exponential}
\label{sec:counter}

\begin{proposition}\label{pr:counter}
For each fixed \(d>0\) there are formulas of tree size \(O(n)\)
with \(\occ(f)=\{d\}\) for which a uniform exponent exists and the
least one exceeds \(n(2^n-1)\).
\end{proposition}
\begin{proof}
First use depth one. At main worlds \(M\) store three ground bits
\(B,C,X\) indicating the beginning of a block, the incoming carry
and a binary digit. Use the eight disjoint roles for the possible
triples, and let \(M\) be their union. Write
\(N\theta=\B(M\to\theta)\). The update is
\[
   g(p)= M\land\chi_n\land\all M p .
\]
The following conditions form \(\chi_n\). The operator \(N\) in
these conditions is universal, even when there is no main successor.
\begin{enumerate}
\item Every stretch of \(n\) consecutive main worlds contains a
beginning. Use \(F_1=B\) and \(F_{j+1}=B\lor N F_j\), and require
\(F_n\).
\item A beginning is followed by \(n-1\) nonbeginnings and then a
beginning, along every path that far. Use
\(G_0=B\), \(G_{j+1}=\neg B\land N G_j\) and require
\(B\to N G_{n-1}\).
\item Require \(B\to C\). If \(C\land X\) holds, require
\(N(\neg B\land C)\). Otherwise require \(N(B\lor\neg C)\).
\item If \(C\) and \(X\) differ, require \(N^nX\). Otherwise
require \(N^n\neg X\).
\end{enumerate}
Every displayed recursion uses one copy of its predecessor, hence
the size is linear. Along a path with consecutive successful tests,
complete blocks are \(n\) binary digits in order from least significant
to most significant. Item~3 propagates the carry in addition by one
and forbids overflow into a new beginning. Item~4 writes the new
digit. In particular there can be no infinite path passing every
test. If no uniform exponent existed, the model constructed in
Proposition~\ref{pr:bound} would give such a path, since at every
live main world another is required.

For the converse estimate take a serial line of blocks counting
cyclically from \(0\) through \(2^n-1\), setting the carries by the
ordinary addition rule. The first \(n(2^n-1)\) worlds pass the
tests, including the look ahead into the final block. Starting
with every main world live keeps the first one live for at least that
many steps. Ground labels can be realized on the line as in
Section~\ref{sec:basics}. Apply Lemma~\ref{le:stretch} for \(d>1\).
\end{proof}

\section{Two kinds of tiling}\label{sec:dom}

A tile system \(\T=(T,H,V)\) consists of a finite nonempty set and
two binary relations on it. A tiling is an array \(a:\Z^2\to T\)
such that \(H(a_{i,j},a_{i+1,j})\) and \(V(a_{i,j},a_{i,j+1})\)
always hold. A periodic tiling has positive horizontal and vertical
periods. We use the following classical facts in the form recorded in
\cite[Definition~3.4 and Theorem~3.5]{otto}.
\begin{itemize}
\item Tileability is \(\pv\)-complete and periodic tileability is
\(\sv\)-complete.
\item The systems with no tiling and the systems with a periodic
tiling are recursively inseparable.
\end{itemize}
The quadrant formulation there is equivalent. Arbitrarily large
squares suffice for a plane tiling by compactness of the product
of copies of the finite alphabet, after centering the squares.
An eventually periodic quadrant has a periodic rectangle in its
tail, which extends periodically in both directions.

\begin{lemma}[Reduction criterion]\label{le:criterion}
Suppose an effective construction in a given depth class associates
to each \(\T\) an update \(g\), with \(f(p)=\neg g(\neg p)\), such that
\begin{align}
  \neg\mem(f)&\quad\Longleftrightarrow\quad \T\text{ tiles the plane},
       \label{eq:t1}\\
  \neg\fin(f)&\quad\Longleftrightarrow\quad \T\text{ tiles periodically}.
       \label{eq:t2}
\end{align}
Then all assertions of the last row of Theorem~\ref{th:main} hold
in that class.
\end{lemma}
\begin{proof}
Complement the two equivalences and use Lemma~\ref{le:upper}.
A recursive separator of \(\mem\) and \(\neg\fin\) would pull back
to a separator of the two inseparable domino classes. The gap
\(\fin\land\neg\mem\) belongs to \(\pv\). Fix a tile system that tiles
but has no periodic tiling. Such a system exists by inseparability,
since otherwise the two enumerable classes would partition all
systems. The coordinatewise product of this fixed system with the
input tiles exactly when the input tiles, and never periodically.
Applying the construction to the product proves gap hardness.
\end{proof}

We will also use a temporal compactness observation. A \emph{past}
is a frame with subsets \(P_t\) for all integers \(t\le0\), satisfying
\(P_t=g_F(P_{t-1})\) at every such \(t\).

\begin{lemma}[Pasts]\label{le:past}
Failure of \(\mem(f)\) is equivalent to the existence of a past with
\(P_0\ne\varnothing\). Failure of \(\fin(f)\) is equivalent to the
existence of such a past on a finite frame, and the past can then
be chosen periodic in time.
\end{lemma}
\begin{proof}
For the first assertion use first-order compactness with one
binary relation, unary predicates for the \(P_t\), their global
update equations under the standard translation, and a point in
\(P_0\). Every finite part follows by running a sufficiently long
counterexample. Conversely, each initial segment ending at zero
refutes the corresponding exponent. On a fixed finite frame the
images of \(\mathcal P(W)\) under successive powers decrease to a
finite set on which the update acts as a permutation. If no power
is constantly empty, that stable set contains a nonempty member.
Extend its orbit periodically.
\end{proof}

\subhead{A polarity restriction}
If \(g_F\) is monotone on every frame, the union \(P=\bigcup_{t\le0}P_t\)
in the lemma satisfies \(P\subseteq g_F(P)\).
Conversely, any nonempty such \(P\) witnesses survival for every
exponent by induction. Thus failure reduces to satisfiability of
\(p\) somewhere under the global assumption \(p\to g(p)\).
Filtration through the subformulas preserves this global assumption
at every quotient world, so \(\mem\) and \(\fin\) coincide.
The problem for syntactically positive input is \(\expt\)-complete
by \cite[Theorem~23]{bv} and the positive lower bound in
Section~\ref{sec:one}. For antitone \(g_F\), a constantly empty
power forces \(g_F(\varnothing)=\varnothing\), hence \(g_F\) is
already constantly empty. This gives \(\psp\)-completeness for
syntactically negative input by the ground case.
Conjugation preserves both polarities.

\section{Any two positive depths}\label{sec:pos}

Fix \(0<a<b\), and set
\[
 e=\gcd(a,b),\quad r=b/e,\quad s=a/e,\quad
 L=ra=sb,\quad k=b-a,\quad h=r-s=k/e .
\]
An arm of length \(L\) can be read in \(r\) short steps or \(s\)
long steps. Crucially, a disjunction over all the endpoints of the
arm gives the same set of endpoints for both readings, on every
frame. The time difference \(h\) will measure one vertical tile step.

\begin{theorem}\label{th:pos}
For each \(0<a<b\) the criterion of Lemma~\ref{le:criterion} is
realized by a formula with only occurrence depths \(a,b\).
\end{theorem}

\subsection{The formula}
Use a main role \(M\) and fix an injective code of the tiles by
\(\ell\ge1\) bits. A vector represents a tile only when it is a
codeword. The assertion that two vectors represent an \(H\)-pair,
for example, is the finite disjunction over \((u,v)\in H\) of
the corresponding tests for the two exact words.

For each bit \(j\) introduce a word \(U_j\) of length \(a\) and a
word \(W_j\) of length \(L\). The letters are fresh roles, distinct
at all positions in all words. The last letter of each word is a
source. Introduce a separate idle role \(I\). A source of role \(S\)
has update
\begin{equation}
  \some{I^{a-1}S}p\ \land\ \some{I^{a-1}M}p.             \label{eq:source}
\end{equation}
The two paths may be separate. For a proper nonzero position \(i\)
of \(W_j\) divisible by \(a\), set the update to
\(\some{W_j(i,i+a]}p\), using the subword from \(i+1\) through
\(i+a\). At positions divisible by \(b\) use the analogous
\(b\)-step rule. No position gets two rules, by minimality of \(L\).
All remaining nonmain roles have update zero.

At a main world use the following vectors of tests, one coordinate
for each \(j\).
\[
 X_j=\some{U_j}p,\qquad
 A_j=\some{W_j(0,a]}p,\qquad B_j=\some{W_j(0,b]}p .
\]
Testing the bits separately by diamonds \(k\) main steps farther on could
pool bits from different descendants. We require the entire
horizontal comparison at each descendant separately. Write \(X=u\) for the corresponding conjunction of
literals in the \(X_j\), and similarly for the other vectors.
The main update is
\begin{equation}\label{eq:main}
 (\all M)^{a}p\ \land\ (\all M)^{b}p\ \land\
 \bigvee_{\substack{v,u\in T\\ V(v,u)}}
 \left(
 X=u\ \land\ B=u\ \land\ A=v\ \land\
 [M]^k\bigvee_{H(u,w)}(X=w)
 \right),
\end{equation}
where \([M]\theta=\B(M\to\theta)\) and powers of tests mean
composition. The nested universal test is evaluated as a single formula at each
such descendant. Its occurrences of \(p\) lie at depth \(k+a=b\). The
first two conjuncts force nonempty main continuations down to
the stated depths, and the other occurrences have depth \(a\)
or \(b\). Equations~\eqref{eq:source}--\eqref{eq:main}, together
with the subword rules, specify \(g\) completely.

\subsection{Two readings on arbitrary frames}

In a past, evaluate the main update for time \(t\) with \(p=P_{t-1}\).
Let \(X(x,t)\) denote the local vector at that update. For a main
world \(x\) let \(C_j(x,z)\) be the truth value at \(x\) of
\(\some{W_j}P_z\), using predicate notation for the last argument.
The short and long readings at time \(t\) are
\begin{equation}
                 A_j(x,t)=C_j(x,t-r),\qquad
                 B_j(x,t)=C_j(x,t-s).
                 \label{eq:arms}
\end{equation}
Indeed expanding the update at the first interior position
concatenates a further subword and subtracts one unit of time.
This ends at the source. It uses no assumption of functionality,
absence of cycles, or even existence of a matching path.
It follows that \(A(x,t)=B(x,t-h)\). Whenever \(x\) is live at both
times, \(X(x,t-h)\) and \(X(x,t)\) form a vertical pair. When \(x\)
is live at \(t\), the last test in \eqref{eq:main} compares its tile
with the local vector at \emph{each} \(k\)-step main descendant at
that same update.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.28cm,y=.76cm,>=Stealth,
  every node/.style={font=\small},main/.style={circle,draw=ink,fill=shade,minimum size=6mm,inner sep=0pt}]
\foreach \x in {0,1,2,3,4,5,6}{
 \node[main] (p\x) at (\x,0) {\(\x\)};
}
\foreach \x/\y in {0/1,1/2,2/3,3/4,4/5,5/6}
  \draw[->,gray] (p\x)--(p\y);
\foreach \x/\y in {0/2,2/4,4/6}
  \draw[->,ink,thick] (p\x) to[bend left=40] (p\y);
\foreach \x/\y in {0/3,3/6}
  \draw[->,ink,thick] (p\x) to[bend right=32] (p\y);
\node at (3,1.08) {three readings of length \(2\)};
\node at (3,-1.23) {two readings of length \(3\)};
\end{tikzpicture}
\caption{For \(a=2,b=3\) the word has length six. Its internal
positions used for the two computations are disjoint. Both readings
end at the same set of sources, one round apart.}
\label{fig:arm}
\end{figure}

\subsection{Extracting a tiling}
From any live point of a past one obtains a live main point, moving
back a finite number of times. The interior updates advance strictly
along their word, and a live source requires a live main world
by \eqref{eq:source}. Shift time so a main world \(x_0\) is live at
zero. Follow a main path \(x_0,x_1,\ldots\), using a fixed choice
of main successor at each world whenever possible. By induction on
\(j\), \eqref{eq:main} makes every point
\[
             x_{aj+ku}\quad(0\le u\le j)
                \qquad\text{live at time }-j .
\]
The required path continues indefinitely, since the rightmost live
point supplies a further \(b\) steps. For \(j=hy\), the indices are
precisely the multiples \(ki\) with \(sy\le i\le ry\).
Consequently
\begin{equation}
             (i,-y)\ \longmapsto\ X(x_{ki},-hy),
             \qquad y\ge0,\quad sy\le i\le ry,
             \label{eq:wedge}
\end{equation}
is a tiling of this region. Horizontal adjacency follows from the
universal \(k\)-step test. Equation~\eqref{eq:arms} gives the
vertical adjacency. For any width \(N\) one may take \(y\) from a
sufficiently large \(Y\) through \(Y+N\) and use the common interval
\([s(Y+N),rY]\). This gives arbitrarily large squares.

In the finite case take the periodic past of Lemma~\ref{le:past}.
The chosen path is ultimately periodic, say with period \(q\), and
the past has some period \(P\). On the tail, the array in
\eqref{eq:wedge} repeats with horizontal period \(q\) and vertical
period \(P\) whenever both entries are present. A rectangle with
one extra row and column verifies the seams of a \(q\)-by-\(P\)
periodic tiling.

\subsection{Realizing a tiling}
Given a plane tiling \(z\), take a main line of worlds \(x_i\),
\(i\in\Z\), directed towards increasing indices. Make all main bits
constantly one. We want their local vectors at update time \(t\)
to encode
\[
       u(i,t)=z_{\lfloor i/k\rfloor,\lfloor t/h\rfloor}.
\]
Attach one private path for each word at each main world. At time
\(v\) prescribe the endpoint of \(U_j\) to carry bit \(j\) of
\(u(i,v+1)\), and the endpoint of \(W_j\) to carry bit \(j\)
of \(u(i,v+s)\). These streams can be realized by \eqref{eq:source}.
For a prescribed bit stream \(\sigma\), give its source an \(a\)-step
path through \(I\)'s to the next source of its own role, and another
to a main world. The \(m\)-th source on the chain carries
\(\sigma(v+m)\) at time \(v\). The subword rules determine interior
bits by the corresponding shifts, and idle bits are zero.

This is a simultaneous trajectory. Its short and long readings are
the words for \(u(i,t-h)\) and \(u(i,t)\), while the horizontal
comparison uses \(u(i+k,t)\). Thus every main update succeeds.
The graph before adding structural markers is serial. For periods
\(q,P\) of \(z\), take \(kq\) main worlds on a cycle and close every
source chain after \(hP\) sources. The same trajectory now uses a
finite frame. Lemma~\ref{le:past} proves the two reverse implications
and completes the proof of Theorem~\ref{th:pos}.

\section{Reading only the present world and its successors}
\label{sec:local}

We now work at depths \(0,1\). This is the part in which arbitrary
branching and the small size of the local state matter most.
The update at a world may inspect its own old bit and the old bits
one edge away. A world on a distinguished path must transmit
information through a single bit while checking the next world on
the path. We first construct the elementary checks, then specify the
formula and prove that its signals can be decoded.

\begin{theorem}\label{th:zero}
The criterion of Lemma~\ref{le:criterion} is realized at occurrence
depths zero and one.
\end{theorem}

\subsection{Local update rules}

There is an anchor role \(A\) and a row role \(R_*\). Each row
describes one column of the desired tiling as time varies.
Anchor updates include their own old bit \(p\) as a conjunct.
Every other active role has the guard
\[
                        G=\some A p .
\]
In a past, at a fixed world, \(G\) can change from true to false
but never back. A set of anchor successors need not be finite for
this conclusion. Long-lived auxiliary signals must therefore be
supported by long-lived anchors. Introduce roles \(E,Q\), the
abbreviations \(J=\some E p\), \(T_*=\all Q p\), and the following
updates. Each use of a separately indexed test of kind \(B,Z,D\)
has its own distinct role.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Role & Update & Use\\
\midrule
\(E\) & \(G\land J\) & Arbitrary stream\\
\(Q\) & \(G\land\neg p\) & Alternating input\\
\(B\) & \(G\land J\land\neg p\) & Exclude adjacent ones\\
\(Z\) & \(G\land J\land(p\lor T_*)\) & Restrict rises to one parity\\
\(D\) & \(G\land((T_*\land\neg p\land J)\lor(\neg T_*\land p))\)
& Compare at distance two\\
\bottomrule
\end{tabular}
\end{center}
In these expressions \(p\) is always the old bit at the world whose
update is being specified. In particular \(T_*\) reads the old
bits at its own \(Q\)-successors.

A \emph{left tail} is an interval of integer times \(t\le t_0\).
The threshold may depend on the world. The following lemma is the
reason we can work with arbitrary frames.

\begin{lemma}[Binary signals]\label{le:signals}
In any past the following statements hold on a left tail of each
fixed world of the indicated kind.
\begin{enumerate}
\item A \(B\)-stream has no adjacent ones.
\item All rises \(0\to1\) of a \(Z\)-stream end at times of a single
parity.
\item A \(D\)-stream is constant or never has ones two ticks apart.
In particular \(101\) is excluded.
\end{enumerate}
With a permanently live anchor all the following streams can be
realized on a graph of one's choice. An \(E\)-stream is arbitrary.
For \(B,Z\) the respective conditions in items 1 and 2 suffice.
For \(D\) one can realize any collection of pairs of consecutive
ones, zero elsewhere, with pair starts all of one parity and at
least four apart. Periodic choices can be realized on finite graphs.
\end{lemma}

\begin{proof}
The first claim follows directly from \(\neg p\). Every \(Q\)-world
that is live at a given time alternates at all earlier times back
from that time, because its guard was true for all earlier updates.
Consequently at a fixed observer \(T_*\) either never holds or
alternates on a left tail. Indeed if it holds once, \emph{all} the
chosen \(Q\)-successors were simultaneously one then, so they
alternate in synchrony throughout the past up to that reading.
This avoids any common-threshold assumption on infinitely many
successors.

At a \(Z\)-world a rise requires \(T_*\). At a \(D\)-world the guard
is constant on a left tail. A false guard gives zero. With true
guard and no trigger the bit is held. With alternating trigger, in
every two updates one is a hold and one requires the previous bit
to be zero to produce one. The two endpoints cannot both be one.

For realization, a path of \(E\)-worlds with one edge to the anchor
at each world implements a shift. To prescribe \(\sigma(t)\) at
its start, put \(\sigma(t+i)\) at position \(i\) at time \(t\).
Thus the input \(J\) of any helper can be prescribed by an independent
path, taking the one-tick offset into account. A single \(Q\)-world
can supply either alternating phase. Set \(J\) equal to the intended
output at a \(B\)-world or a \(Z\)-world, aligning \(T_*\) with the
rise parity for \(Z\). For \(D\), trigger on the parity of the
starts and set \(J\) high at the starts only. The next update holds
the bit, and at the following trigger it drops. Cyclic shifts
realize periodic input streams. All these specifications can be
made simultaneously, using disjoint auxiliary worlds sharing the
same anchor.
\end{proof}

\subsection{How to impose a test}

At an anchor or row world the update is a finite disjunction over
labels. A true output is called a \emph{visible tick}. It admits
a label witnessing the corresponding disjunct. No label is assumed
at an invisible tick. Each disjunct can request that an indexed
helper \(Y\) read one or zero, by including \(\all Y p\) or
\(\all Y\neg p\), respectively. We also require \(\D Y\) for each
helper used at the world, even when a particular disjunct leaves
it unrestricted. The convention for a row successor is the same.

For decoding, fix one successor of each requested role once and
for all at the observing world. Its bit one tick earlier satisfies
every request made of that role, independently of the choices of
witnessing disjuncts. Thus Lemma~\ref{le:signals} holds for these
readings on a common left tail at the observer, because the number
of roles is finite. We never choose a new successor at each tick.
For realization, one successor per role suffices.

\subsection{A clock checked by its visible ticks}
Each label has a phase \(c\in\Z/12\Z\), written \(0,\ldots,11\).
The following tests apply at both anchors and rows.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item For every unordered pair of phases that are not neighbors
on the cycle, including a repeated phase, use a \(B\)-test. Require
a one whenever the label has either phase.
\item For each \(a\) use two \(D\)-tests. Require both to be one
at \(a\). Require the first to be zero outside \(\{a,a+1\}\)
and the second to be zero outside \(\{a-1,a\}\).
\item For each \(r\in\Z/12\Z\) use a \(Z\)-test whose reading is
required to be one exactly when \(c-r\in\{0,2,3\}\), and zero at
all other phases.
\end{enumerate}

\begin{lemma}[Orientation]\label{le:orientation}
On a sufficiently early left tail, every run of at least five
consecutive visible ticks has phases increasing by one modulo
twelve. A forward clock meets all the tests, even if some of its
positions are invisible.
\end{lemma}
\begin{proof}
By (C1) consecutive phases are neighbors. If three successive
phases were \(a,b,a\), one of the two tests in (C2) would have
readings \(101\). Thus a run has constant direction. For five
decreasing phases choose \(r\) so their differences from \(r\)
are \(4,3,2,1,0\). Test (C3) would give \(01101\), with rises
three ticks apart. Lemma~\ref{le:signals} excludes this.
For the forward clock, set the \(B\)-readings high precisely on
the requested phases. The \(D\)-readings can be high on both
members of their indicated pairs, and the \(Z\)-readings have rises
at \(r,r+2\) modulo twelve. All are realizable by the lemma.
An omitted observation only removes constraints.
\end{proof}

\section{Encoding a column}\label{sec:column}

\subsection{Data and comparisons}
Let \(\ell\ge1\) and choose different \(\ell\)-bit strings
\(b_1\cdots b_\ell\) for the tiles. Give a tile \(u\) the word
\begin{equation}
       \code(u)=001\,(1b_1)\cdots(1b_\ell)\,1
          \qquad(m=2\ell+4\text{ bits}).
          \label{eq:code}
\end{equation}
Only the first two positions form a pair \(00\), also in any
concatenation. We index letters from zero and write
\(\code_j(u)\) for bit \(j\). The marker will force two readings
of a word sequence to use the same boundaries.

An anchor has only phase labels. At a row, phase zero carries no
further label. At each of the other eleven phases the label also
carries
\[
       \lambda=(j,u,v),\qquad 0\le j<m,\qquad H(u,v).
\]
Here \(u\) is the tile in this column, \(v\) the tile in the next,
and \(j\) indicates the bit to be communicated. Define the allowed
transition \(\lambda\leadsto\lambda'\) by
\begin{equation}
 \begin{cases}
  j'=j+1,\quad (u',v')=(u,v), & j<m-1,\\
  j'=0,\quad V(u,u'), & j=m-1 .
 \end{cases}
 \label{eq:move}
\end{equation}
In the second line the new label already satisfies \(H(u',v')\).

We will use tests on two events at odd phases \(a,b\). Each event
means that a specified phase occurs, possibly with a specified
payload. Use a fresh \(D\)-test, require one at either event, and
require zero at all phases outside
\begin{equation}
                       \{a,a+1,b,b+1\}.                 \label{eq:support}
\end{equation}
Suppose a row has runs of at least five consecutive visible ticks
arbitrarily far in the past. By Lemma~\ref{le:orientation} these
runs include five distinct phases and hence require a zero in
this test. The constant-one alternative of Lemma~\ref{le:signals}
is impossible on any left tail. Thus on a sufficiently early
tail the two events cannot occur two ticks apart. For realization,
whenever the requested times of one are of one parity and separated
by at least four, use pairs of ones starting at those times. The
second tick of each pair is permitted by \eqref{eq:support}.

Impose the following further tests at every row.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item Use \eqref{eq:support} for phases \(5,1\), without payload
restrictions.
\item For \(c=1,\ldots,10\) and each pair of distinct payloads
\(\lambda,\lambda'\), use a fresh \(B\)-test requiring one at
\((c,\lambda)\) or \((c+1,\lambda')\). This forces equality across
consecutive visible phases from 1 through 11.
\item For each forbidden transition
\(\lambda\not\leadsto\lambda'\), use \eqref{eq:support} for the
events \((11,\lambda)\) and \((1,\lambda')\).
\end{enumerate}
All the tests are finite. For a correct forward clock with the
intended labels, the two events in (R1) have spacings four and
eight. In (R2) a requested adjacent pair cannot occur. In (R3)
the only possible spacing two would cross from 11 to 1 with a
forbidden transition. All remaining spacings there are at least
ten and even. These facts give exactly the hypotheses needed
for the helper realizations.

\subsection{The complete update}
A test of a bit against \(b\in\{0,1\}\) uses \(p\) for \(b=1\)
and \(\neg p\) for \(b=0\). A request on row children uses the
nonempty universal test \(\all{R_*}\). In every disjunct require
existence of row children and of the relevant fixed list of helper
roles as specified above. The rules for a visible tick are as follows.

\subhead{Anchor}
Require the old bit \(p\), tests (C1)--(C3), and a one on all
row children except at phase zero, where their bits are unrestricted.

\subhead{Row}
Require \(G\land J\), tests (C1)--(C3) and (R1)--(R3), and the
conditions in the following table. The column for the previous bit
refers to this row itself. The last column refers to all its row
children one tick earlier.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Phase & Previous bit & Bit read from the next row\\
\midrule
\(0\)            & \(1\) & \(1\)\\
\(1\)            & \(\code_j(u)\) & \(1\)\\
\(6\)            & \(1\) & \(\code_j(v)\)\\
\(2\)--\(5\), \(7\)--\(11\) & \(1\) & \(1\)\\
\bottomrule
\end{tabular}
\end{center}
In particular the first tick after a zero must have phase one
if it is visible. An intended zero at the data position can be
implemented by setting \(J\) false there. The rule has no access to
an external clock. Each line stands for a collection of disjuncts
indexed by its labels. Together with the helper table and the ground
role convention this is an effective description of a single
formula. All references to a previous bit are at depth zero or one.
No other propositional letter occurs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.69cm,y=.75cm]
\foreach \c in {0,...,11}{
 \node[font=\small] at (\c,.87) {\(\c\)};
 \foreach \y in {0,-1}
  \draw[fill=shade,draw=white] (\c-.49,\y-.44) rectangle (\c+.49,\y+.44);
 \ifnum\c=0\else\node at (\c,0) {\(1\)};\fi
 \ifnum\c=6\else\node at (\c,-1) {\(1\)};\fi
}
\foreach \c/\y/\v in {0/0/x,6/-1/y}{
 \draw[fill=ink,draw=white] (\c-.49,\y-.44) rectangle (\c+.49,\y+.44);
 \node[white] at (\c,\y) {\(\v\)};
}
\node[anchor=east,font=\small] at (-.67,.87) {phase};
\node[anchor=east,font=\small] at (-.67,0) {current row};
\node[anchor=east,font=\small] at (-.67,-1) {next row};
\draw[->,ink,thick] (0,-.36) to[bend right=45] (1,-.36);
\draw[->,ink,thick] (6,-.62)--(6,-.32);
\end{tikzpicture}
\caption{One interval in the aligned time coordinate. At phase one
the current row checks its own previous bit \(x\). At phase six it
checks the next row's bit \(y\). If \(x=0\), the current row makes
no demands at phase zero. The proof must exclude a spurious zero
directly below that gap.}
\label{fig:phase}
\end{figure}

\section{Decoding and realization at depth one}\label{sec:decode}

\subsection{Synchronization}

For a row world, call any tick at which its output bit is zero
a gap. In what follows a statement on a left tail may be restricted
to an earlier tail a finite number of times.

\begin{lemma}[No false restart]\label{le:restart}
Consider a fixed row whose gaps, on a left tail, occur only at
times in two residue classes \(\alpha,\alpha+6\) modulo twelve.
Then on a left tail the following hold.
\begin{enumerate}
\item All gaps are in a single one of the classes, and gaps occur
arbitrarily far in the past.
\item For some representative \(\beta\) of that class, every
visible tick \(t\) has phase \(t-\beta\bmod 12\).
\item There is one payload \(\lambda_k=(j_k,u_k,v_k)\) on phases
\(1,\ldots,11\) following each time \(\beta+12k\). Successive
payloads satisfy \(\lambda_k\leadsto\lambda_{k+1}\). At these
data times the bits of the row are \(\code_{j_k}(u_k)\), and
six ticks later it reads \(\code_{j_k}(v_k)\) from every row child.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix a witness label at each visible tick. The distance between gaps
is at least six, so every complete intervening run has length at
least five. Lemma~\ref{le:orientation} applies to all these runs
on a left tail, with a possible truncation at the right boundary
removed by shortening the tail. Thus all the tests of
\eqref{eq:support} see required zeros arbitrarily far back.
We can use their distance-two exclusion simultaneously.

There cannot be an entire left tail of ones. Otherwise the phases
there increase cyclically by one. Test (R2) gives a single payload
from phase 1 through phase 11, and (R3) gives \eqref{eq:move}
across each boundary. In particular index zero occurs repeatedly.
At its phase 1 the previous bit must be \(\code_0(u)=0\), a
contradiction.

Now take successive gaps with distance \(6\bmod 12\). The first
visible tick after the first gap has phase 1 by the previous-bit
test. Hence the last one before the second gap has phase 5.
The first visible tick after the second gap has phase 1 again.
These readings are two apart, contrary to (R1). Since the only
possible distances are \(0\) and \(6\bmod 12\), all sufficiently
early gaps have the same residue. Resetting to phase 1 after
each gap fixes the phase of every visible tick, including any
visible data position.

All the positions from 1 through 11 are now visible. Tests (R2)
and (R3) give the asserted payload sequence, whether or not the
intervening phase zero is visible. The tests at 1 and 6 give the
two bit equalities.
\end{proof}

\subsection{From a past to the plane}

Suppose there is a past containing a live point. If it is not
already an anchor, the guard gives a live anchor one tick earlier.
Move the time origin to such an anchor. Its old-bit condition makes
it live at every time \(t\le0\). Select one row child \(w_0\),
then a row child \(w_1\) of \(w_0\), and so on, using a fixed
choice at each world. The next paragraph proves inductively that
each choice is available. In the aligned time coordinate \(\tau\)
write
\[
          x_i(\tau)=\mathbf 1_{P_{\tau-i-1}}(w_i).
\]
Thus a row observes its child's bit at exactly the same aligned
time. All row lemmas are invariant under a fixed translation in
time.

The anchor's visible ticks have phases increasing by one on a
left tail. Write \(\alpha\) for any representative of its phase-zero
times modulo twelve. All gaps of \(x_0\) lie at those times, so
Lemma~\ref{le:restart} applies with \(\beta=\alpha\).
Inductively assume that the data positions in \(x_i\) are
\begin{equation}
                       \alpha+6i+12k.                   \label{eq:data}
\end{equation}
A visible tick requires a row child, so \(w_{i+1}\) exists. Its
gaps can occur at the positions \eqref{eq:data} where the parent
might be silent, or six ticks later where the parent explicitly
requests a bit. The latter positions include compulsory zeros
arbitrarily far in the past, since \(j_k=0\) recurs and
\(\code_0(v)=0\). The lemma forces the latter residue for
\(w_{i+1}\), establishing \eqref{eq:data} with \(i+1\).

Write \(\lambda_{i,k}=(j_{i,k},u_{i,k},v_{i,k})\) for the resulting
payload. At any fixed pair of neighboring rows, on a common left
tail,
\[
      \code_{j_{i,k}}(v_{i,k})
       =x_{i+1}(\alpha+6(i+1)+12k)
       =\code_{j_{i+1,k}}(u_{i+1,k}).
\]
Both sides are concatenations of words of length \(m\), up to a
terminal partial word. Their occurrences of \(00\) coincide, so
their word boundaries agree. Injectivity gives equality of the
neighboring tile readings on complete words. This also aligns the
word boundaries with those of row zero, for each fixed finite
number of rows. Relation \(H\) holds by the choice of payloads,
and \(V\) by \eqref{eq:move}. Given any finite width, intersect
only the finitely many left tails needed for that width. There
are then arbitrarily many complete words in the common past.
We obtain arbitrarily large squares and hence a plane tiling.

\subhead{Why the finite-frame conclusion is stronger}
On a finite frame take a past with period \(P\). The row path
is eventually periodic with some period \(q\). In actual time, the
bit of row \(i\) at the \(k\)-th aligned data position is
\[
          \mathbf 1_{P_{\alpha+5i+12k-1}}(w_i).
\]
It is unchanged by increasing \(i\) by \(qP\) on the periodic part,
or \(k\) by \(mP\), whenever both times are defined. Choose a strip
of \(qP+1\) consecutive rows in the periodic part and \(P+1\)
complete successive words in their common past. Their first and
last columns agree, as do the first and last tile levels. The
rectangle therefore closes to a torus. This argument uses no
periodicity of the choices of witnessing disjuncts.

\subsection{From the plane to a past}

Conversely let \(z\) be a tiling. Take one permanently live anchor
and a path of row worlds \(w_i\), \(i\ge0\), with the anchor
pointing to \(w_0\). Give every nonanchor active world an edge
to the anchor. Take \(\alpha=0\) and use the forward phase schedule
in aligned time, with data positions \(6i+12k\). Write \(k=mn+j\)
with \(0\le j<m\), also for negative \(k\). At the position in
question put bit \(\code_j(z_{i,n})\), and put one at all other
positions. On the eleven following positions use payload
\[
                     (j,z_{i,n},z_{i+1,n}).
\]
The anchor reads only ones outside its phase zero. At each visible
row position the previous-bit and child tests hold: the two data
positions differ by six and both use the same \(k\).
The \(H\) and \(V\) relations give exactly the allowed transitions.
Prescribe \(J\) at each row to equal the desired output. This makes
every desired zero independent of other disjuncts.

The verifications after Lemma~\ref{le:orientation} and
\eqref{eq:support} supply simultaneous helper readings. At phases
where no condition is imposed one uses the stated full clock and
pulse patterns. Realize them by Lemma~\ref{le:signals}, shifting
each reading one tick back to account for observation, and attach
the structural markers. Every auxiliary source can use the same
permanently live anchor. This defines a past by simultaneous
verification of the updates.

If the tiling has periods \(q,P\), use a row cycle of length
\(q\cdot12mP\). Advancing by this many rows repeats the tile
column and shifts actual data times by a multiple of \(12mP\).
All specified streams can be chosen periodic in actual time with
period \(12mP\), including the alternating triggers. Use cycles for
all \(E\)-paths. This gives a finite frame and proves the converse
in both cases. Lemma~\ref{le:past} completes Theorem~\ref{th:zero}.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
The one-depth results were proved in Section~\ref{sec:one}.
For a pair of positive depths use Theorem~\ref{th:pos}. For
\(\{0,b\}\) use Theorem~\ref{th:zero} and Lemma~\ref{le:stretch}.
Every larger set contains one of these pairs. Apply
Lemma~\ref{le:criterion}.
\end{proof}

\section{A constant number of argument occurrences}\label{sec:constant}

The two constructions so far may use more argument occurrences as
the tile set grows. We can put all the instance data into ground
formulas. We give the auxiliary coding explicitly to preserve the
periodic part of the reduction as well.

\begin{lemma}[Prescribed columns]\label{le:column}
There exist a fixed finite tile system \((T_*,H_*,V_*)\) and a
map \(\chi:T_*\to C\) to a fixed finite alphabet with the following
property. From a nonempty tile system \(\T\) one can compute a
nonempty word \(c_0\cdots c_{n-1}\) over \(C\). The system \(\T\)
tiles the plane if and only if the fixed system has a tiling \(z\)
with
\[
                        \chi(z_{x,y})=c_{x\bmod n}.
\]
The same equivalence holds for periodic tilings.
\end{lemma}

\begin{proof}
Index the given \(t\) tiles from \(0\) to \(t-1\). Take
\(n=t^2+2\), and set \(A_i=ti\) and \(B_i=i\).
All sums \(A_i+B_j\) are distinct and less than \(n\).
The letter at column \(x\) gives six flags, for membership of
\(x\bmod n\) in the following sets:
\[
 \{0\},\quad \{A_i\},\quad\{B_i\},\quad
 \{A_i+B_i\},\quad \{A_i+B_j:H(i,j)\},\quad
 \{A_j+B_i:V(i,j)\}.
\]
Call the last three flags equality, east and north. We describe
fixed local constraints on a grid of bits over these letters.

\subhead{Squares}
A bit \(s\) is constant across each horizontal row. At the start
of each width-\(n\) strip, identified by the first flag, a bit
\(d\) equals \(s\). Elsewhere \(d\) copies its southwest neighbor.
In each horizontal segment of the strip require exactly one \(d\).
This is a fixed local rule: a running bit starts at zero at the
left boundary, records whether a one has been seen, forbids a
second one and must finish at one before the next boundary.
At horizontal offset \(x\) the bit is \(s(y-x)\). Therefore every
\(n\) consecutive values of \(s\) have exactly one one. Subtracting
successive sums gives \(s(y+n)=s(y)\). Rows with \(s=1\) are the
bottoms of a common division into \(n\)-by-\(n\) squares. In local
coordinates \(0\le x,y<n\) the bit \(d\) marks \(x=y\).

\subhead{Pair tests}
In each square four further lines are chosen. Use two vertical
lines at offsets \(A_i,A_j\) for the present and north tiles, and
two horizontal lines at heights \(B_{i'},B_k\) for the present and
east tiles. Each line is a separate field. Require constancy along
its direction inside a square and exactly one mark in the transverse
direction, using the same running-bit rule. Check the \(A\)-flag
on the vertical lines and the \(B\)-flag where each horizontal line
meets \(d\). Across a north boundary compare the north mark below
with the present vertical mark above, at every column. Across an
east boundary compare the east mark on the left with the present
horizontal mark on the right, at every row.

Copy each of the last three column flags into a separate bit on
the bottom row. Elsewhere this bit copies its southeast neighbor
within the square, with zero used if that neighbor would lie
outside. Thus it reads the corresponding flag of \(x+y\) whenever
\(x+y<n\). At the three intersections
\[
        (A_i,B_{i'}),\qquad (A_i,B_k),\qquad (A_j,B_{i'})
\]
require, respectively, equality, east and north. All the sums are
in range. The first check forces \(i=i'\), the second \(H(i,k)\),
and the third \(V(i,j)\). These checks and the boundary comparisons
extract the desired tiling. Conversely any tiling supplies all
the indicated lines and bits, including the running bits.

All constraints have bounded radius independent of \(t\).
To use only nearest-neighbor relations take as tiles fixed-size
square windows satisfying the central tests, with overlaps checked
in each direction. The color \(\chi\) reads the central letter.
Overlapping windows reconstruct the whole array. A periodic small
grid yields a periodic array of squares by taking periods divisible
by \(n\). Conversely, periodic macro data give periodic line,
diagonal and running-bit fields, hence periodic windows.
\end{proof}

\begin{theorem}\label{th:bounded}
For each \(0\le a<b\), all the two-depth conclusions of
Theorem~\ref{th:main} hold with a constant bound, depending only
on \(a,b\), on the number of occurrences of \(p\) in the expanded
formula. One can use a fixed formula template with only ground
parameters.
\end{theorem}
\begin{proof}
Use the fixed system of Lemma~\ref{le:column} in the appropriate
construction. Refine the main role, or the row role in the
depth-zero construction, by mutually exclusive ground marks
\(P_0,\ldots,P_{n-1}\), using the structural labels of
Section~\ref{sec:basics}. Its old name now denotes their union.
Let \(C_e=\bigvee_{j:c_j=e}P_j\). Whenever the current tile is
tested to be \(u\), impose \(C_{\chi(u)}\) at that world. In
Section~\ref{sec:pos} this is a conjunct at \(X=u\) in
\eqref{eq:main}. In Section~\ref{sec:column} it is a conjunct
in every row disjunct with payload \((j,u,v)\).

For positive \(a\), add the single ground conjunct at the main
update
\[
                 \bigvee_{i<n} \bigl(P_i\land[M]^k P_{i+1\bmod n}\bigr).
\]
In \eqref{eq:wedge} the selected sites are \(k\) main steps apart,
so the column marks increase by one across every extracted row.
A site used on different rows of the wedge has the same mark.
Conversely assign \(x_i\) the mark of \(\lfloor i/k\rfloor\bmod n\).
For depths zero and one add the analogous ground conjunct to
each row update with \([R_*]\) in place of \([M]^k\). Every row
world is visible on a left tail at all the payload phases. Thus
successive row worlds again have successive marks. Give \(w_i\)
mark \(i\bmod n\) in the converse construction. For either finite
realization take the horizontal tile period to be divisible by \(n\).

More explicitly, when extracting squares, keep the index marks
as a finite extra field. They are constant vertically and increase
modulo \(n\) horizontally. Compactness preserves these conditions,
and in the finite case the repeated world on the selected path has
the same mark, including across the seam. A horizontal translation
gives the phase specified in Lemma~\ref{le:column}. Thus both
equivalences in Lemma~\ref{le:criterion} survive. The changes
substitute only ground tests at a fixed number of places.
Lemma~\ref{le:stretch} covers \(a=0<b\) in general.
\end{proof}

\section{Arbitrary targets and fixed operations}\label{sec:targets}

The role of the target in this problem is unusually precise.
A target \(h(\vec x)\) is \emph{essentially nonground} if changing
the valuation on a fixed frame can change its value at a fixed
point. This is equivalent to failure of
\(h(\vec x)\equiv_{\K}h(\bot,\ldots,\bot)\).
We now allow the empty power \(f^0\) in membership tests, as
required for projections.

\begin{proposition}\label{pr:alltargets}
The classifications in Theorem~\ref{th:main} hold with arbitrary
finite lists of targets in place of \(\top\). If the generator
has all occurrences of \(p\) at positive depths and the single
target \(h\) is essentially nonground, the two decisions coincide
and are in \(\psp\), even without uniform occurrence depth.
\end{proposition}
\begin{proof}
Every term of arity \(r\) is \(f^n(x_i)\). If the target is ground
up to equivalence, let \(H=h(\bot,\ldots,\bot)\). Conjugate \(f\)
by the involution \(p\mapsto p\oplus H\), where \(\oplus\) is
exclusive-or. Thus
\[
           g_H(p)=f(p\oplus H)\oplus H.
\]
A positive power of \(f\) equals \(H\) precisely when the same
power of \(g_H\) is constantly empty. Occurrence depths are
unchanged and the translation is polynomial in tree size.
For an essentially nonground target and a positive minimum
occurrence depth \(a\), take a finite witness tree of height at
most \(\operatorname{md}(h)\) with two valuations disagreeing
on \(h\), using \cite[Theorem~22]{bv}. A witnessing power on
that frame must have \(an\le\operatorname{md}(h)\), since all
its input occurrences are at depth at least \(an\).

If none of these finitely many powers at any projection works
uniformly, put one finite counterframe for each candidate together
with the witness tree in a disjoint union. This refutes framewise
membership. The polynomially bounded powers have polynomial-size
circuits by retaining the common suffixes of substitutions.
Modal equivalence on these circuits takes polynomial space by a
depth-first search: store truth records for the gates at each level
and recursively check one required successor at a time with all
the box restrictions. The number of simultaneous records and the
length of each record are polynomial.

At depth zero the only maps at each point are the four unary
Boolean functions, so \(f^3=f\). Test powers zero, one and two.
If \(f\) is ground it suffices to test powers zero and one.
Disjoint unions again give the framewise conclusions. In the
unrestricted cases the upper bounds follow by the argument of
Lemma~\ref{le:upper} at each input projection. The original ground
target provides every lower bound.
\end{proof}

\subhead{Why the strictly positive minimum matters}
When depths zero and \(b>0\) are permitted, the mixed-depth lower
bounds survive for a \emph{fixed essentially nonground} target.
Set \(M=\D\B\bot\), and relativize a hard generator \(f\) to \(M\)
by restricting all its modal quantification to \(M\)-successors.
Call the result \(f^M\). Take
\[
             F(p)=(M\land f^M(p))\lor(\neg M\land p),
             \qquad h(p)=M\lor p .
\]
On \(M\) the iterates are precisely those of \(f\) in the induced
subframe, and elsewhere the input is left unchanged. Every frame
can occur as this subframe: give each old world an edge to a new
dead end. The construction preserves finiteness. The target depends
on its argument at a dead end, and the empty power cannot work
on a frame with \(M\ne\varnothing\). This proves both reductions
for the pair \(\{0,b\}\). The same relativization works simultaneously
for several generators and preserves positivity.

\subsection{Which fixed generators allow an effective search?}

For a fixed unary \(f\) at most one equivalence class of ground
targets is attainable. If a power is constant, every later power
is that same constant by composing on the right. On every finite
frame the same argument gives uniqueness there, hence global
uniqueness by the finite model property. Each fixed-generator ground
problem is thus either empty or a single decidable equivalence
class. The argument does not compute this choice from \(f\).
Proposition~\ref{pr:alltargets} now gives a polynomial-space
algorithm for every fixed guarded \(f\) and arbitrary targets, for
either quantifier order, nonuniformly in \(f\).

There is another effective test which can also handle unguarded
generators. For a unary operation \(u_F\) on a finite frame write
\[
  \nu_F(u)=\min\{j\ge0:\ker(u_F^j)=\ker(u_F^{j+1})\}.
\]
Here the kernel identifies two subsets exactly if they have the
same image. Kernels increase with the exponent, and equality at
one step implies equality forever. Equivalently \(\nu_F(u)\)
is the maximum number of steps needed to enter a cycle on
\(\mathcal P(W)\).

\begin{proposition}[A bound from the target]\label{pr:kernel}
For a unary target \(h\) one can decide whether some finite frame
satisfies \(\nu_F(h)>1\). If so, one can compute a bound on the
exponents of \emph{every} unary generator representing \(h\),
and uniform and framewise membership coincide and are decidable.
For each fixed generator \(f\) with unbounded \(\nu_F(f)\) over
finite frames, uniform membership is decidable for all unary targets.
\end{proposition}
\begin{proof}
Ask for global truth of \(h^2(p)\leftrightarrow h^2(q)\) and
local failure of \(h(p)\leftrightarrow h(q)\), with \(p,q\)
independent. Filtration preserves these requirements and
\cite[Theorem~23]{bv} decides them. If successful, find a finite
witness \(F\) by enumeration. If \(h_F=f_F^n\) and
\(n\ge 2^{|W|}\), then \(f_F^n\) and \(f_F^{2n}\) already have
the same kernel. This contradicts the witness. The resulting
finite exponent bound gives decidability and the disjoint-union
argument gives equivalence.

Otherwise \(\nu_F(h)\le1\) on every finite frame. If
\(h\equiv_{\K} f^n\) with \(n\ge1\), then the equality of kernels
at \(n,2n\) forces \(\nu_F(f)\le n\) on every such frame.
Under the unboundedness hypothesis only the identity power
remains to be tested.
\end{proof}

\section{A dynamical dichotomy}\label{sec:dyn}

The single-depth argument detects more than arrival at a particular
constant. A power is \emph{independent of its input} if
\(f^n(p)\equiv_{\K} f^n(q)\) for distinct letters \(p,q\).
It is then equivalent to a ground formula, which may have different
values at different worlds.

\begin{theorem}[Loss of the input or shifts of every period]
\label{th:shift}
Suppose every occurrence of \(p\) in \(f\) has depth \(d>0\).
Exactly one of the following alternatives holds.
\begin{enumerate}
\item Some power is independent of its input. The first such power
has exponent at most singly exponential in the formula length.
\item For every \(m\ge1\) there is a finite frame \(F_m\) with
\(O_f(m)\) worlds and an injection
\(\iota_m:\{0,1\}^{\Z/m\Z}\to\mathcal P(F_m)\) satisfying
\[
           f_{F_m}(\iota_m(z))=\iota_m(\sigma z),
           \qquad (\sigma z)_j=z_{j+1}.
\]
\end{enumerate}
The first alternative is \(\expt\)-complete for each fixed \(d>0\).
In particular, for such \(f\) finiteness of the set of uniform
powers, eventual independence of the input on every finite frame,
and eventual uniform independence are equivalent.
\end{theorem}

\begin{proof}
Use the construction of Section~\ref{sec:one} with two valuations,
the local test
\[
            (p\leftrightarrow f(p))\land(q\leftrightarrow f(q))
\]
and the root condition \(p\ne q\). The layer argument now tests
whether \(f^n(p)\) and \(f^n(q)\) can differ. The same elimination
either gives the asserted exponent or produces a fixed finite
model with \(d\) cyclic layers and two assignments \(U_0,U_1\)
on layer zero that differ somewhere and are each fixed there.
Here being fixed there makes sense because all paths of length
\(d\) from a layer end in that layer. The resulting map \(T_i\)
on each layer \(i\) is independent of the input on the others.

To make this a statement about total assignments, for each
\(i\ne0\) choose a cycle of \(T_i\). Let \(P\) be a common multiple
of their lengths, taking \(P=1\) if there is no such layer.
Use \(mP\) copies of the graph indexed by \(j\bmod mP\).
Keep the copy index on edges between successive layers except
on the passage from layer \(d-1\) to layer zero, where it
increases by one. This includes \(d=1\).
Every ground formula is preserved by projection to the old graph
because every old successor lifts and every new edge projects.
All paths of length \(d\) increase the copy number exactly once.
Consequently the updated assignment in layer \(i\) of copy \(j\)
is \(T_i\) applied to the assignment in layer \(i\) of copy \(j+1\).
This follows also by induction on subformulas, using the common
occurrence depth at the input leaves.

In layer zero of copy \(j\) use \(U_{z_{j\bmod m}}\).
On each remaining layer put the chosen cycle in reverse order
along the copies, so that \(T_i\) of the next assignment is the
present assignment. These background values stay fixed and the
bits rotate as claimed. The two assignments on layer zero are
distinct, hence the encoding is injective. This supplies all
periods and rules out any identity between two different powers.
Conversely an input-independent power stays unchanged on further
composition and precludes the second alternative even for \(m=2\).

The upper bound follows from type elimination. For hardness we
adapt the global-satisfiability reduction to ensure that the empty
input stays empty. Add a fresh letter \(r\) marking old worlds,
and restrict each modal quantifier of \(\theta\) to \(r\)-successors
to form \(\theta^r\). Require globally
\[
   \Phi=\D\top\land(r\to\theta^{\,r})
        \land\bigl(r\lor\D r\bigr).
\]
Given a global model of \(\theta\), mark its old worlds and add
one unmarked world, reached from every old world and pointing to
one old world. The induced marked model is unchanged. Conversely
a nonempty global model of \(\Phi\) has a nonempty marked part
satisfying \(\theta\). Apply the ground translation to \(\Phi\)
and use \(g=M\land\Phi^*\land\all M p\).
Now \(g(\bot)\equiv_{\K}\bot\), so independence is exactly reaching
the empty constant. The same lower-bound argument and the distance
change of Lemma~\ref{le:stretch} apply.
\end{proof}

\subhead{What changes at two depths}
Say that an operation is stationary on a frame if for some \(n\)
one has \(f_F^{n+1}=f_F^n\) as tables. Uniform stationarity asks
for a single such exponent over all frames.

\begin{corollary}\label{co:dyn}
For any two prescribed distinct depths, the following uniform
problems are \(\sv\)-complete: existence of an input-independent
power, stationarity, and finiteness of the set of powers.
Existence of an input-independent power on every finite frame,
and stationarity on every finite frame, are \(\pv\)-complete.
\end{corollary}
\begin{proof}
The upper bounds are by direct enumeration or finite tables.
In both constructions proving Theorem~\ref{th:main} the empty
input stays empty. Thus independence is equivalent to killing.
For the other conclusions add a fresh stream role to either
construction. At positive depths use rule \eqref{eq:source} with
a fresh source name, and at depths zero and one use a fresh copy
of the \(E\)-rule whose shift edge points to that copy and whose
guard still reads the anchor. No original role reads the added
stream. A live added bit requires a live main point or anchor
one round earlier. The extra role thus has no effect on the
two killing equivalences. The construction for \(\{0,b\}\)
is obtained by distance change.

A tiling gives a permanent main signal or anchor. The extra
stream can then realize an arbitrary binary sequence as the trace
at one point, and hence refute any proposed equality of distinct
powers. A periodic tiling gives a finite realization with a
nonconstant alternating trace, refuting stationarity there.
When a killing exponent exists the corresponding powers do
stabilize. Conjugation preserves all these properties.
\end{proof}

For a simple example illustrating the limits of
Theorem~\ref{th:shift}, take \(f(p)=\B p\land\B\B p\).
Its \(n\)-th power checks precisely the distances from \(n\)
through \(2n\). On each finite frame the relation powers eventually
cycle, so the union over that growing interval is eventually fixed.
There is no uniform stationarity: a line with \(p\) false precisely
at distance \(n\) distinguishes powers \(n\) and \(n+1\).
On a one-point loop the operation is the identity. Thus the
operation loses neither its input nor the distinction between its
uniform powers, yet it supports no nontrivial temporal cycle on a
finite frame.

The generators considered so far use one variable and unrestricted ground tests. A
bound on full modal depth is a different restriction. In fact for
one variable and a fixed bound on full depth there are only finitely
many equivalence classes over \(\K\), by the usual induction on
modal types. Classifying by occurrence depth keeps the ground tests unrestricted
even when every occurrence of \(p\) lies under a single modality.

\section{From powers to words}\label{sec:words}
With one generator, a successful power for \(\top\) forces all
later powers to succeed. With several generators, appending a
letter may destroy success. The search for an exponent now becomes
a search for a word. We first require each generator \(f\) to have
uniform occurrence depth, so \(|\occ(f)|\le 1\). Different
generators may read at different depths.

For a finite alphabet \(\al\) of unary operations, write
\(f_\eps(p)=p\) and \(f_{wa}(p)=f_a(f_w(p))\). Words are in
\emph{chronological order}, with the first update on the left.
A term of positive arity \(r\) using only these generators and
projections is \(f_w(x_i)\) for some \(1\le i\le r\).
A ground formula represents a unary operation ignoring its input.
No constants are available as term constructors unless generated.
For a target \(h(\vec x)\), consider
\begin{align}
  \mem(\al,h)&\iff\exists w,i\quad
      \K\models f_w(x_i)\leftrightarrow h(\vec x),\label{eq:uniform}\\
  \fin(\al,h)&\iff\forall F\text{ finite}\quad\exists w,i\quad
      F\models f_w(x_i)\leftrightarrow h(\vec x).\label{eq:local}
\end{align}
A frame test is for all valuations at all its worlds. In
\eqref{eq:uniform} we could quantify over finite frames after
\(w,i\), by the finite model property. Both definitions extend by
conjunction to a finite list of targets. For \eqref{eq:uniform} this
is clone containment on the Lindenbaum algebra, and for
\eqref{eq:local} it is containment on each finite complex algebra.
Indeed, equality on the Lindenbaum algebra amounts to equivalence
by uniform substitution and evaluation at the free generators.

\begin{theorem}\label{th:words}
For finite bases of unary formulas of uniform occurrence depth,
\(\mem\) is \(\exps\)-complete and \(\fin\) is \(\pv\)-complete.
The depths of the different generators may differ. Both lower bounds
hold already with two positive input generators of occurrence depth exactly
one and target \(\top\). In the uniform lower bound the variable
occurs only once in each generator. With two positive generators
of occurrence depth one and target \(\top\),
\(\fin\land\neg\mem\) is also \(\pv\)-complete.
\end{theorem}

We use polynomial-time reductions for space complexity and
computable many-one reductions for the arithmetical hierarchy.
The two generators in the theorem vary with the instance. For a fixed
basis of this kind and varying targets, Theorem~\ref{th:fixed} gives a
polynomial-space algorithm for each of the two questions.
Every depth-one lower bound also holds at any other prescribed
positive depth \(d\). Replace each modality by its \(d\)-fold
iterate. This evaluates the old formula on the \(d\)-step relation.
Subdividing edges into private paths of length \(d\) embeds any old
frame, on its old vertices, as a generated subframe of such a
relation, preserving finiteness. The same replacement commutes with
composition and leaves the target \(\top\) unchanged.

\subhead{Why the easier quantifier order changes}
In \eqref{eq:uniform} a word may fail on a new tree at every length.
The possible tree types can be computed without fixing a frame.
To refute \eqref{eq:local}, one finite graph must defeat all words.
A successful test on that graph may require a decision about a
particular successor that is consistent across arbitrarily many
different words. We exploit precisely this consistency.

Theorem~\ref{th:mixed} and Corollary~\ref{co:singlemix} show
that a change to just one of the two generators suffices to make
the uniform question \(\sv\)-complete. The construction works
for any prescribed pair of occurrence depths, including zero and
one. Both generators remain positive, meaning that all occurrences
of their argument are positive. Theorem~\ref{th:fixedpair} gives
a fixed pair with undecidable ground membership, and
Corollary~\ref{co:bounded} bounds the number of input occurrences
in the fixed-target problem. Proposition~\ref{pr:boundedframe}
gives an analogous bound at depth one, and
Theorem~\ref{th:finite} classifies finiteness of the unary part
of the generated clone. Corollaries~\ref{co:orientation} and
\ref{co:fixedbox} separate the effects of the two modalities on
truth and on arbitrary ground targets. Theorem~\ref{th:union}
gives an exponential time decision for framewise truth when
the generators preserve binary unions and truth.

\begin{center}\small
\begin{tabular}{@{}p{.59\linewidth}cc@{}}
\toprule
Two positive unary generators over \(\K\) & Uniform & Framewise\\
\midrule
Both read at depth one, target \(\top\)
& \(\exps\) & \(\pv\)\\
One reads at \(a,b\), the other at \(b\), target \(\top\)
& \(\sv\) & \(\pv\)\\
Fixed uniform-depth pair, arbitrary target
& \(\psp\) & \(\psp\)\\
Fixed pair reading at \(a,b\) and \(b\), ground target
& \(\sv\) & \(\pv\)\\
\bottomrule
\end{tabular}
\end{center}
\noindent Here \(0\le a<b\). Entries give completeness in the
indicated class. For fixed pairs the lower bounds are attained by
a suitable pair. The polynomial-space upper bounds apply to every
fixed uniform-depth pair, nonuniformly for the framewise case.

\section{Regular languages of successful words}\label{sec:upper}

\begin{theorem}\label{th:regular}
For a finite uniform-depth unary basis and a fixed input projection, the words
witnessing \eqref{eq:uniform} form an effectively constructible
regular language. For total input tree length \(n\), a deterministic
automaton with at most \(2^{2^{O(n)}}\) states suffices. Nonemptiness
is decidable in exponential space.
\end{theorem}
\begin{proof}
Fix \(i\). Take the subformula closure \(\Gamma\) of the target,
\(x_i\), and all ground parts of the generators. Use a single diamond,
expanding boxes by duality. There are \(O(n)\) members. A type is a
truth assignment to \(\Gamma\) respecting the Boolean operations.
Let \(\Theta\) be the realizable types. To compute them, start with
all types and eliminate a type when some true diamond lacks a
remaining witness consistent with every false diamond of the type.
This keeps every realized type. At stability one obtains a model
by adding all required witnessing edges, as proved by induction over
subformulas.

After \(w\) the state is the relation
\[
  S_w=\{(\tau,b)\in\Theta\times\{0,1\}:
      \text{some pointed model has type }\tau
      \text{ and } f_w(x_i)\text{ has value }b\}.
\]
Initially \(b=\tau(x_i)\). The state is accepting precisely when
\(b=\tau(h)\) for every member. This gives the state count.

We detail the transition because different occurrences of the same
argument may interact. For the next generator \(f_a\) of depth \(d\),
let \(L_j\) be the list of its nonground subformula occurrences
with exactly \(j\) modal ancestors. At level \(d\) each such
subformula can be evaluated by Boolean operations from the one
argument bit and ground entries of \(\tau\). Make one record of
\(\tau\) and all values in \(L_d\) per member of \(S_w\).
In particular, two occurrences at a leaf use the same bit.

Proceed from \(j=d-1\) down to zero. A candidate record consists
of a type and the values in \(L_j\). Check Boolean consistency.
Among the records at \(j+1\), allow as children those that contradict
no false diamond of the candidate, both for the type and for the
new subformulas. For each of its true diamonds require a witness
among these allowed children. This is necessary. It is also
sufficient, since the witnesses can be taken as disjoint pointed
trees and grafted under one new root with the prescribed valuation.
All formulas below the grafts retain their values. By induction the
records at level zero give exactly \(S_{wa}\) upon retaining the
value of \(f_a\). The construction includes \(d=0\) without any
grafting. For a ground generator just read its value in \(\tau\).

Each table has singly exponentially many records of linear bit
length. A shortest path to an accepting state need never revisit
a state. Guessing its letters and maintaining a counter up to the
state bound takes exponential nondeterministic space, hence
deterministic exponential space by Savitch's theorem. Iterate over
input projections and the target list.
\end{proof}

If the target depends essentially on at least one variable, a
shorter search often suffices. We return to this point in
Section~\ref{sec:border}. The lower bound below needs only the
constant target.

\subhead{Upper bound for a single finite graph}
On a finite frame every operation is a finite table. Start with
the projections of the requested arity and close under left
composition by the generators. This process terminates and decides
membership on the frame. Enumeration of the finite frames
semidecides failure of \eqref{eq:local}, giving the \(\pv\) upper
bound.

\subhead{Switching to zero}
For the lower bounds we give updates \(g_a(p)\) and ask whether a
word induces the constantly empty operation. Replacing each
generator by \(f_a(p)=\neg g_a(\neg p)\) changes this into the
target \(\top\), since the conjugations cancel in compositions.
We call a word whose update is constantly empty a killing word.
Its value must be empty for \emph{every} initial subset of the
frame. A lower bound may work with one chosen initial subset to
refute a proposed killing word.

\section{Missing paths in a succinct graph}\label{sec:graph}

A succinct labelled graph has vertices encoded by \(s\) bits, a
Boolean formula \(D(x)\) specifying admissible codes, and formulas
\(E_a(x,y)\) specifying edges. A path may start and finish anywhere.
A word is missing if it labels no path. We give the succinct argument
explicitly. For the related explicitly listed automata with all
states initial and final see Kao, Rampersad and Shallit
\cite[Theorem~5 and Lemma~6]{krs}.

\begin{lemma}\label{le:graph}
Existence of a missing word is \(\exps\)-hard for binary succinct
graphs whose tests are Boolean formulas. There are polynomial-size
families indexed by \(n\) for which the shortest missing word has
length at least \(2^{2^n}\).
\end{lemma}
\begin{proof}
Fix a deterministic exponential-space decider on input \(x\).
Use \(S=2^m\) cells, with \(m\) polynomial in \(|x|\), and choose
the alphabet of configurations to mark the head and its state at
the scanned cell. The machine is fixed. With separators, a candidate
accepting history has the form
\[
           \#C_0\#C_1\#\cdots\#C_t\#,\qquad |C_i|=S .
\]
An automaton accepts the complement of the set of correct accepting
histories. Its states have polynomially many bits. Here are the
checks, including how to represent their transitions.
\begin{enumerate}
\item A format branch counts cell positions with an \(m\)-bit
counter and a flag for completion of a block. It accepts a missing
or misplaced separator, a missing block, a wrong length, or a head
count other than one, with the head count saturated at two.
End-of-input errors are allowed by the final-state predicate.
\item A branch scans the first block against the input and the
prescribed initial symbols. A disjunction of comparisons with the
\(|x|\) input addresses suffices for the input zone. Another branch
records whether the last block contains an accepting head. A halting
head followed by another block is an error.
\item An error in adjacent configurations can be recognized by
guessing a block and position. Store the position in \(m\) bits
and the three symbols around it, using a fixed boundary symbol
outside the block. The preceding symbol can be carried while
scanning, and the next symbol completes the triple. Compare the
symbol at the saved position in the very next block with the
fixed local transition table. A mismatch gives an accepting branch.
Insist that the compared position has actually been reached.
\end{enumerate}
The automaton is a nondeterministic union with a set of initial
states. On a correct accepting history every branch rejects.
On a word of correct format the deterministic machine rule fixes
each next cell from its triple, so the list detects every remaining
error. The finite controls, counter copies, equality tests and
increments all have polynomial-size Boolean \emph{formulas}. For
example, bit \(i\) of an increment is the exclusive-or of the old
bit and the conjunction of all less significant old bits. Specifying
all bits separately costs \(O(m^2)\). The construction therefore
requires no hidden circuit expansion.

Let \(N\) be this automaton, with a nonempty initial set. Add one
outside vertex \(o\) and two new letters \(\lhd,\rhd\).
The old letters follow \(N\) inside and loop at \(o\).
The letter \(\lhd\) sends every vertex to all initial states.
The letter \(\rhd\) sends the final states to \(o\) and loops at
\(o\), with no other edges. Now allow arbitrary starts and finishes.
If \(w\) is rejected by \(N\), then \(\lhd w\rhd\) is missing.
Conversely a word has a path from \(o\) if every old-letter block
begun by \(\lhd\) has an accepting run, even requiring this of a
block ended by a fresh \(\lhd\) or by the end of the word. Thus a
missing word contains a rejected block. These tests are polynomial
in the succinct description.

Finally choose a constant \(b\) and a surjection from \(b\)-bit
blocks to the alphabet. A new vertex stores an old vertex and a
partial block of length less than \(b\). Each bit appends to this
block, and the completing bit performs the decoded edge and clears
the block. If every old word labels a path, any bit string has a
path starting with an empty buffer. For a missing old word \(w\)
concatenate \(b\) copies of an encoding of \(w\), inserting one
padding bit between consecutive copies. Whatever the initial buffer
length, some copy starts aligned, which precludes a path.
The encoding preserves the stated polynomial size. If a binary
word is missing, its complete blocks from the empty alignment must
already decode to a missing old word.

For the length bound use a fixed machine on \(1^n\) that initializes
\(2^n\) binary cells, counts from all zeros through all ones before
accepting, and uses \(O(2^n)\) space including its workspace.
Its unique correct accepting history has length at least
\(2^{2^n}\). Neither transformation above can shorten the minimum
below that length.
\end{proof}

\subsection{Modal realization}

Use the ground markers \(L_i=\D^i\top\land\neg\D^{i+1}\top\).
For a vertex with \(s\) state bits take
\[
       M=\D^{s+2}\top\land\D L_0,\qquad X_i=\D L_i
          \quad(1\le i\le s).
\]
Ground bits can be realized independently by private marker paths
of the appropriate heights. An extra edge to an unmarked loop gives
each old vertex unbounded height even at the end of a path. Neither
the loop nor the markers satisfy \(M\).
Write \(A=M\land D(X)\), and let \(Y_i=\D(A\land X_i)\).
The two updates are
\begin{equation}
 g_a(p)=A\land\D(A\land p)\land E_a(X,Y)
 \land\bigwedge_{i=1}^s
   \big(\B(A\to X_i)\lor\B(A\to\neg X_i)\big).
 \label{eq:graph}
\end{equation}
The only occurrence of \(p\) is positive and at depth one.
All admissible successors of a successful world have the same
state \(Y\), so the arbitrary successor witnessing \(\D(A\land p)\)
gives an actual \(a\)-edge in the input graph. Descending through
a composition extracts a path labelled by the reverse of the
chronological word. Conversely realize a given path as a finite
chain with the indicated states and set the input true at its
end. The reverse chronological word keeps the start live.
Hence a uniform killing word exists exactly when some word is
missing, with equality of minimum lengths. The substitution of
ground bits in \eqref{eq:graph} has polynomial cost.

Together with Theorem~\ref{th:regular} this proves the uniform
classification. Moreover, for input length \(N\) there is a
constant \(\delta>0\) and an infinite family with minimum witness
length at least \(2^{2^{N^\delta}}\), after decreasing \(\delta\)
to absorb the polynomial size of the construction. In particular
a single-exponential bound with any polynomial exponent is impossible.

\subhead{Why the finite-frame reduction will need another idea}
In \eqref{eq:graph} even one finite frame can realize all the
paths of the input graph. Use one world for each vertex and
each choice of a single outgoing edge, and one dummy choice at
sinks. Connect a world that chose an edge to all the worlds for
its endpoint. For a required path choose the corresponding copies.
All successors have one state as required. Thus nonexistence of
a uniform killing word here also precludes framewise killing.
The next construction reverses this feature.

\section{Testing a finite tiling by words}\label{sec:tests}

We reduce from the complement of the periodic tiling problem
of Section~\ref{sec:dom}. We first use a larger alphabet of
instructions. Section~\ref{sec:two} reduces it to two letters
without changing the occurrence depth. We use the disjoint
ground roles of Section~\ref{sec:basics} and the notation
\(\some Yp=\D(Y\land p)\), \(\all Yp=\D Y\land\B(Y\to p)\).
Each update table denotes the disjunction of its entries guarded
by the corresponding roles. Untyped worlds receive zero.

\subsection{Data worlds and a positive test of equality}
Use data roles indexed by a tile \(u\), an incoming direction
\(i\in\{0,1\}\) and two bits \(y,z\). Write \(\row_i\) for the union
of the roles with incoming direction \(i\), and
\(\row=\row_0\lor\row_1\).
A horizontal move goes to any successor in \(\row_0\), a vertical
move to any successor in \(\row_1\).
At a data world with tile \(u\) and bits \(y,z\), the ground
condition \(\chi\) requires a successor in each direction and the
following restrictions on \emph{every} such successor.
\[
\begin{array}{c|c|c}
\text{move} & \text{successor tile }u' &\text{successor bits }(y',z')\\
\hline
0 & H(u,u') & (y,z\oplus y)\\
1 & V(u,u') & (1-y,z)
\end{array}
\]
Here \(\oplus\) is addition modulo two. Each restriction is just
a box with a finite disjunction of ground roles at its endpoint.

The point of the two bits is that the two paths around a square
have \emph{opposite} values of \(z\). After a further sequence of
vertical steps the values are still opposite. We can therefore test
agreement of the underlying tile information using only positive
occurrences of the argument \(p\).

Let \(B_i\theta=\B(\row_i\to\theta)\). For \(u\in T\) and
\(\eta\in\{0,1\}\), let \(J_{u,\eta}\) be the ground predicate whose
bit at a data world of tile \(v\) is
\(\mathbf 1_{v=u}\oplus z\oplus\eta\). The instructions on data
worlds are given by
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Instruction & Update on data worlds & Function\\
\midrule
\(O\) & \(\chi\) & Inspect local edges\\
\(I_{u,\eta}\) & \(J_{u,\eta}\) & Start a tile query\\
\(W\) & \(B_1p\) & Move the query up one step\\
\(P\) & \(B_{1-i}p\) on \(\row_i\) & Take the other direction\\
\(D\) & \(B_0p\lor B_1p\) & Compare both orders\\
\(L\) & \(\B(\row\to p)\) & Check all children\\
\(X\) & \(\bot\) & End a test\\
\bottomrule
\end{tabular}
\end{center}
The complete tests, written in chronological order, are
\begin{equation}\label{eq:tests}
   O L^n X,\qquad
   I_{u,\eta}\,W^k P D L^n X
       \qquad(n,k\ge0,\ u\in T,\ \eta\in\{0,1\}).
\end{equation}
For an observer \(s\) outside the data graph, a test passes if \(s\)
has at least one data child and all its data children read one
immediately \emph{before} \(X\). This is independent of the initial
bits, since \(O\) and \(I_{u,\eta}\) overwrite the data.

\begin{lemma}[One family of suffixes]\label{le:commute}
If all tests pass at one world of a finite frame, \(T\) tiles
periodically. Conversely a periodic tiling gives a finite data
graph and an observer at which all tests pass.
\end{lemma}
\begin{proof}
Start at one data child \(x_0\) of the observer. Tests with \(L^n\)
make the relevant checks hold at every data world reachable by a
data path, including length zero. In particular \(O\) allows a fixed
choice of one horizontal successor \(r(x)\) and one vertical
successor \(v(x)\) at each such world. Write \(\tau(x)\) for its
tile.

Fix a reachable \(x\), a tile \(u\) and \(k\ge0\). For each value
of \(\eta\) the data bit produced by \(I_{u,\eta} W^k P D\)
is the disjunction below.
\begin{equation}
      B_0 B_1 B_1^k J_{u,\eta}
          \quad\lor\quad B_1 B_0 B_1^k J_{u,\eta}.
      \label{eq:pair}
\end{equation}
Both paths have nonempty endpoint sets by \(\chi\). The two tests
for \(\eta=0,1\) require that one entire set has \(J_{u,0}=1\)
and one entire set has \(J_{u,0}=0\). These must be different
sets. On the first path in \eqref{eq:pair} the final value of
the auxiliary bit is \(z\oplus y\), on the second it is
\(z\oplus(1-y)\). Removing this opposite bit leaves the \emph{same}
tile indicator on the two paths, for every \(u\). In particular
\begin{equation}
      \tau(v^k(v(r(x))))=\tau(v^k(r(v(x)))) .
      \label{eq:swap}
\end{equation}
The points themselves need not coincide. Equation~\eqref{eq:swap}
allows an adjacent horizontal and vertical step to be exchanged
whenever the remaining suffix is purely vertical. Repeating the
exchange gives
\[
              \tau(r(v^j(x)))=\tau(v^j(r(x))).
\]
It follows that \(\tau(v^j(r^i(x_0)))\) tiles the quadrant.
Vertical compatibility is immediate and horizontal compatibility
uses the last equality at \(r^i(x_0)\). Powers of each of the
two chosen maps on a finite set are eventually periodic as maps.
The resulting common tail in the two coordinates provides a torus.

For the converse take a periodic rectangle with opposite sides
identified and use both incoming copies and all four bit pairs
at every cell. Each copy points to the right neighbor's copy 0
and to the upper neighbor's copy 1, using the updated bits in the
table for \(\chi\). Both orders around a square, followed by any
number of vertical steps, reach the same cell with opposite values
of \(z\). Formula \eqref{eq:pair} is therefore true for either
choice of \(\eta\). Let the observer point to any chosen cell copy.
\end{proof}

\subsection{Keeping the observer alive}

The preceding tests have to be implemented as unrestricted words,
including incomplete and malformed programs. Add an observer
role \(\sx\) and four control roles \(C_q\) for the states
\[
                    \off,\quad \rd,\quad \prp,\quad \ok.
\]
The finite control is reset by \(O\) to \(\ok\) and by each \(I_{u,\eta}\)
to \(\rd\). Its other nonterminal transitions are
\[
 \rd\xrightarrow{W}\rd,\qquad 
 \rd\xrightarrow{P}\prp,\qquad \prp\xrightarrow{D}\ok,\qquad
 \ok\xrightarrow{L}\ok .
\]
All unspecified transitions lead to \(\off\), as does \(X\).
From the initial state \(\off\), the state just before \(X\) is
\(\ok\) exactly when a suffix ending with that \(X\) is a test
of \eqref{eq:tests}.

On a reset, give one to exactly the control role for the new state
and zero to all other control roles. For a letter \(a\) other than
a reset or \(X\), update role \(C_j\) by
\[
                 \bigvee_{\delta(q,a)=j}\some{C_q}p.
\]
On \(X\) give role \(C_{\off}\) the bit \(\some{\sx}p\) and all
other control roles zero. At an observer the update on letters
other than \(X\) is \(\all{\sx}p\). On \(X\) it is
\begin{equation}\label{eq:end}
     \all{\sx}p\ \land\
       \left(\bigvee_{q\ne\ok}\some{C_q}p\
                    \lor\ \all{\row}p\right).
\end{equation}
Here and in the data table, all variable occurrences have depth one.

\begin{proposition}\label{pr:large}
If a periodic tiling exists, some finite frame admits no killing
word. Otherwise every finite frame admits a killing word.
\end{proposition}
\begin{proof}
In the periodic construction of Lemma~\ref{le:commute} use a single
observer with a loop. Give it edges to one world of every control
role. Connect every control world to all control worlds and to the
observer. Start with the observer and \(C_{\off}\) live. Inductively
the observer stays live and exactly the correct control state is
live. At \(X\) an unfinished test has the first disjunct in
\eqref{eq:end}, while a finished test has the second. On the next
tick the control has returned to \(\off\). Thus every word leaves
a live point on this finite frame.

Conversely, on an arbitrary frame after a reset the live control
roles are a subset of the singleton prescribed by the automaton
until \(X\). This follows by induction from the positive transition
rule, even when some roles or edges are missing. Thus at the end of
a well-formed test no erroneous control role can excuse a failure.
When there is no periodic tiling, each observer in a finite frame
has a failed test by Lemma~\ref{le:commute}. That test makes it
zero independently of all incoming bits.

We explain why these individual failures give one killing word.
Choose a function \(s\) on observers, selecting one observer
successor if there is one, and the world itself otherwise.
A one at \(x\) after a suffix of length \(m\) requires a one at
\(s^m(x)\) just before that suffix, by the observer conjunct in
every instruction. Take an initially empty suffix and go through
the finitely many observers in any order. When visiting \(x\),
prepend a failed test for \(s^m(x)\), where \(m\) is the current
suffix length. This forces final zero at \(x\) independently of
the prefix. Earlier requirements remain true under prepending.
After this construction all observers are zero. Append \(X\)
to clear the data and the control, including \(C_{\off}\). This
also covers the case with no observers.
\end{proof}

\section{Reducing to two unary operations}\label{sec:two}

The order of the letters in \eqref{eq:tests} is useful now.
Within a test the only unbounded parts are runs of two instructions.
A fixed window of binary input can produce every test as a
consecutive sequence of decoded instructions, with arbitrary
unimportant instructions between tests.

\begin{lemma}[Binary instructions]\label{le:window}
Effectively from \(T\) one can choose a window length \(b\) and a
function \(\rho:\{0,1\}^b\to\) instructions with the following
properties.
\begin{enumerate}
\item Reading the most recent \(b\) bits including the current one,
every test in \eqref{eq:tests} can be produced as a consecutive
suffix of the output after a suitable input segment, regardless of
the earlier history.
\item \(\rho(0^b)=X\).
\end{enumerate}
\end{lemma}
\begin{proof}
Index the programs \(O\), \((I_{u,\eta},PD)\) by different
integers \(j\) in \(2,\ldots,J\). Take
\(r=3(J+1)\), \(b=r+6\), and let \(B_j\) be the set of length-\(r\)
blocks of the periodic sequence \((10^j)^{\Z}\). A member identifies
\(j\) by the distance between successive ones. There is neither
\(11\) nor \(101\) in such a block.

Use the following suffix rules in order, writing \(z\in B_j\).
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Suffix & Decoded instruction\\
\midrule
\(11110z\) & Initial instruction \(O\) or \(I_{u,\eta}\) of program \(j\)\\
\(z\) & \(W\)\\
\(z1\), where \(z\) ends in \(10\) & \(O\) or \(P\), according to the program\\
\(z11\), where \(z\) ends in \(10\) & \(D\) for the second kind and \(L\) otherwise\\
\(110\), \(1010\), or \(0^b\) & \(X\)\\
All other cases & \(L\)\\
\bottomrule
\end{tabular}
\end{center}
For \(k\) vertical steps use the prefix \(11110\) followed by
\(r+k\) successive bits from the specified periodic sequence
ending in \(10\). For program \(O\) use \(k=0\).
The \(r\)-th of these periodic bits gives the initial instruction.
The next \(k\) windows have no new marker, so give \(W\).
Append a one. Its suffix \(101\) breaks the periodic block and
identifies the exit. For the second kind append one more one to
supply \(D\). Now append \(1^n0\). The first of the \(n\) ones,
if present, gives \(L\) even immediately after the single-bit exit.
Once the suffix has three ones only the default can apply.
The last zero has suffix \(110\) or \(1010\). No earlier input
can affect the indicated instructions, since the first rule needs
only \(r+5\) bits. This proves both properties.
\end{proof}

\subsection{Positive readings of the window}
An ordinary Boolean decoder would test some old bits negatively.
We instead give each position two roles
\(A_{j,0},A_{j,1}\) for \(1\le j<b\). At the input letter
\(\xi\in\{0,1\}\) the history updates are
\[
  A_{1,\xi}:\ \some{\sx}p,\qquad
  A_{1,1-\xi}:\ \bot,\qquad
  A_{j,e}:\ \some{A_{j-1,e}}p\quad(j>1).
\]
Here the notation lists each role with its update. To request bit
\(e\) from \(j\) ticks ago use \(\some{A_{j,e}}p\).
On all old roles use the disjunction, over windows ending in the
current letter, of their positive requests conjoined with the old
instruction for that window. In symbols, with \(G_a(p)\) the old
instruction on the role in question, use
\[
  \bigvee_{w=w_1\cdots w_b,\ w_b=\xi}
    \left(\bigwedge_{1\le j<b}\some{A_{j,w_{b-j}}}p
      \ \land\ G_{\rho(w)}(p)\right).
\]
All occurrences are positive at depth one.

After \(b-1\) warm-up bits a successful request on any frame gives
the correct earlier letter. Expanding it along its role sequence
must reach a true bit of the specified first role, which can only
have been set on the requested letter. Some readings may be absent.
Hence the actual old-role output is bounded above, by inclusion,
by the output of the true decoded instruction on the same input.
The old instructions are all monotone and ignore history roles.
Induction along a segment therefore bounds the actual old-role
values by those of the corresponding decoded segment started
from the same old-role values. This is the reason for using a
positive square test.

\begin{theorem}\label{th:frame}
For the two positive updates there is a killing word on each
finite frame if and only if there is no periodic tiling.
\end{theorem}
\begin{proof}
For a periodic tiling augment the finite construction in
Proposition~\ref{pr:large} with history roles. Each old world has
edges to every history role. A world of \(A_{j,e}\) has a child
of \(A_{j-1,e}\) for \(j>1\), and each first role has an edge to
the observer. Realize all labels by markers. Initialize exactly
the zero roles of the history to one, corresponding to an all-zero
prehistory. As long as the observer is live the history is exact,
so every binary tick executes its decoded instruction. The induction
of Proposition~\ref{pr:large} keeps the observer live for every word.

For the converse apply the backward construction of
Proposition~\ref{pr:large} to the observer worlds. For a suffix of
\(m\) \emph{bits}, choose the failed test for \(s^m(x)\) and prepend
the entire segment of Lemma~\ref{le:window}. Its initial bits may
decode to other instructions. They do not affect the terminal
test, which forces the indicated observer to zero by the inclusion
proved above. Every tick still requires the selected observer
predecessor for an observer to be live. This argument for a segment
assumes there were at least \(b-1\) preceding bits. Prepend that
many warm-up bits once the suffix construction is finished. Then
every required failure holds for every initial valuation.
No observer can revive. After \(b\) more zeros all history roles
are zero, and no old role can pass even the request for the most
recent bit. Thus the whole frame is cleared.
\end{proof}

\subsection{A gap even with a fixed promise}\label{sec:gapexample}

Add two new disjoint roles \(Z_0,Z_1\), their union \(Z\), and
at these worlds use on input \(\eta\) the rule
\[
                 Z_\eta\land\all Z p .
\]
They do not occur in the old role tests and do not need history.
On any finite frame choose one \(Z\)-successor of each \(Z\)-world
when one exists. After \(m\) steps each starting world can be live
for at most one chronological word of length \(m\): its reversal
must match the labels of the selected path. At a dead end no
continuation is possible. For \(2^m>|F|\) some word clears this
component, and it remains zero. Append a word killing the old
component whenever it exists. In the converse direction a finite
obstruction for the old component is realized without extra
\(Z\)-vertices.

For any individual word, a path spelling its reversal, with a
further \(Z\)-successor at the end, gives a counterexample to
uniform killing. The path can be continued by a loop to realize
the markers. The empty word fails as well. Hence the modified
construction always lies in \(\neg\mem\), and membership in
\(\fin\) still means absence of a periodic tiling.
Theorem~\ref{th:regular} gives decidability of \(\mem\), proving
the gap claim and completing Theorem~\ref{th:words}.

\subsection{A fixed bound on occurrences at depth one}
\label{sec:boundframe}

\begin{proposition}\label{pr:boundedframe}
The framewise lower bound of Theorem~\ref{th:frame} holds with
a constant bound on the number of occurrences of \(p\) in each
generator. Only ground predicates have to grow with the tile system.
\end{proposition}
\begin{proof}
It suffices to query a tile index in unary rather than providing
a new letter for each tile. Number the tiles from zero to \(m-1\).
Give the data worlds extra successors of two bit roles with union
\(Z\). Put \(B_Z\varphi=\B(Z\to\varphi)\).
Extend the ground condition \(\chi\) at each data world of tile
\(v\) and bit \(z\) as follows. At each distance \(j+1\) along
bit worlds for \(0\le j<m\), require nonempty universal tests
at every step and require the endpoint's bit role to have value
\(\mathbf 1_{v=j}\oplus z\).
These are finite ground tests. On the realizing torus use private
bit paths with this prefix and repeat bit \(z\) forever afterwards
using a loop.

Replace the tile query \(I_{u,\eta}\) by
\(I_\eta R^j K\). Here \(I_\eta\) initializes bit worlds with
their role bit exclusive-or \(\eta\), \(R\) on bit worlds
uses \(B_Zp\), and \(K\) on data worlds reads \(B_Zp\).
Other entries for these letters on bit and data worlds may be
zero. Clear bit worlds on \(X\). The new test language is
\[
            O L^n X,\qquad
            I_\eta R^j K W^k P D L^n X
                      \qquad(j,k,n\ge0).
\]
Its control is of fixed size. On a graph passing all tests,
\(O\) forces the extended label checks, so every old query is
available for \(j<m\). In the torus model the additional queries
\(j\ge m\) only read \(z\oplus\eta\), still opposite on the two
orders around a square. Thus Lemma~\ref{le:commute} still applies.

For completeness a constant binary window suffices. Take \(r=12\),
and use the sets \(B_2,B_3\) of Lemma~\ref{le:window} at this
length, assigned to the two values of \(\eta\). Use a window of
length \(2r+2\) and the following suffix rules in order. In the
rules for \(z1,z11,z111\) require \(z\) to end in \(10\).
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Suffix & Instruction\\
\midrule
\(1^r0^r11\) & \(O\)\\
\(11110z\), with \(z\in B_{2+\eta}\) & \(I_\eta\)\\
\(z\), with \(z\in B_2\cup B_3\) & \(R\)\\
\(z1,z11,z111\) with the same block condition & \(K,P,D\), respectively\\
\(110,111,011,01\) & \(X,L,D,P\), respectively\\
All others & \(W\)\\
\bottomrule
\end{tabular}
\end{center}
For \(O\) take its listed suffix followed by \(1^n0\). For the
second test use \(11110\) followed by \(r+j\) bits of the chosen
periodic sequence ending in \(10\), and then
\(1\,0^k\,11\,1^n0\). The first one breaks the periodic block by
forming \(101\). If \(k=0\), the next two ones trigger the special
rules for \(P,D\). For \(k>0\), the zero run gives \(W\)'s and
the two ones use \(01,011\). No periodic block can reappear there:
it would contain \(101\) or more than three consecutive zeros,
or would contain \(11\). The last run and zero give \(L^n X\).
This also works for \(n=0\). The window can be warmed up by any
prefix of sufficient length.

Use the positive history construction and the backward elimination
of observers exactly as in Theorem~\ref{th:frame}. The window size,
number of instructions, control graph and number of argument tests
in a data update are all fixed. The tile and bit path conditions
are ground. This proves the assertion even for expanded formulas.
\end{proof}

\section{Targets that retain an input}\label{sec:border}

For an essentially nonground target as defined in
Section~\ref{sec:targets}, the bound on powers extends to words.
The key restriction is that no single generator reads both the
current world and a strict positive depth.

\begin{theorem}\label{th:dependent}
Let every generator be unary and either have only depth-zero
occurrences or have all occurrences strictly below a modality.
For an essentially nonground target, \(\mem\) and \(\fin\) coincide
and are \(\psp\)-complete. There is a polynomial bound on the length
of a witnessing word. Hardness holds for the fixed pair
\(\D p,\B p\).
\end{theorem}
\begin{proof}
Write \(m\) for the full modal depth of the target. There is a
finite rooted tree of height at most \(m\) on which two valuations
disagree at the root on the target. Indeed, apply the finite tree
property \cite[Theorem~22]{bv} to the inequivalence of the target
and its ground substitution. A word with more than \(m\) guarded
letters has all remaining input occurrences at depths exceeding
\(m\). It cannot distinguish those valuations there. Classify
ground letters as depth zero.

Suppose there are \(k\) depth-zero letters. At a fixed world these
are unary Boolean maps. In any maximal consecutive block of such
letters mark the last occurrence of each distinct letter. Between
the marks, and before the first and after the last, replace each
interval by one copy of each letter occurring an odd number of
times, in any fixed order. The resulting block has length at most
\(k+k(k+1)\). To verify it, fix any world. If all used maps are
permutations, they commute and have exponent two. Otherwise the
last constant map at this world is marked. Everything before that
mark is immaterial and every later map is a permutation. The same
compression is therefore correct at every world, irrespective of
the ground parameters. It is an equality of operations, so it
works inside any longer composition.

Only
\[
                        m+(m+1)(k^2+2k)
\]
letters are now needed on any frame that includes the witness tree
as a disjoint component. If no bounded candidate works uniformly,
choose a finite counterframe for every such word and input
projection and take their finite disjoint union with the tree.
This refutes \(\fin\). The reverse implication is immediate.

Guess a bounded candidate. Its composition has a polynomial-size
circuit, and the set of distinct subformulas after substitution is
polynomial in the input length, counting identical copies once.
Modal equivalence on this representation is decidable in polynomial
space. One can guess a consistent truth record at a world and verify
the true diamonds one at a time under all box requirements, recursing
to depth at most the modal depth of the circuit. Storing one record
per level uses polynomial space. Boolean gates are checked locally
in topological order.

For hardness encode any modal formula \(\theta\) by the ground
translation in the construction of \eqref{eq:graph}. Use \(M\) to mark
the original worlds, \(X_i\) to read the letters, and translate
\(\D\psi\) as \(\D(M\land\psi^*)\). More explicitly, on an arbitrary
frame the induced \(M\)-subframe with valuation \(X_i\) evaluates
\(\theta\) as \(\theta^*\). Conversely every model can be expanded
by the marker paths and an unmarked loop. Hence
\(\theta\) is valid exactly when \(M\to\theta^*\) is valid. The
target \(p\land(M\to\theta^*)\) is \(p\) on every dead end, so is
essentially nonground. Every nonempty word in the prescribed pair
is independent of the old bit there. The sole possible uniform
witness is the empty word, which works precisely for valid
\(\theta\). Use ordinary modal validity \cite[p.~30]{bv}.
\end{proof}

For a single generator of strictly positive occurrence depths
the bound reduces to \(m\). This explains why the constant target
is essential for some of the hardest instances. The theorem does
not extend to a generator that reads both the input world and its
successors. The relativization in Section~\ref{sec:targets} gives
undecidability for that case, even after imposing a fixed
essentially nonground target.

\section{Fixing the basis}\label{sec:fixed}

There is a different reason for decidability when the target is
ground and \emph{the basis is fixed}. The decision procedure for
finite frames requires a finite table that cannot in general be
computed uniformly from the basis.

\begin{theorem}\label{th:fixed}
For every fixed finite basis of uniform-depth unary operations,
both membership problems with variable target are in \(\psp\).
For uniform membership, successful targets have witnesses of length
at most \(C_{\al}(1+\operatorname{md}(h))\), with an effectively
computable constant depending on the basis. For framewise membership
the space upper bound is nonuniform in the choice of basis.
Both space bounds are attained for a fixed pair.
\end{theorem}

\begin{proof}
Return to the assumption of one occurrence depth \(d_a\) per
letter, with \(d_a=0\) for ground letters. Write \(d(w)\) for the
sum of the depths and \(m=\operatorname{md}(h)\). Every remaining
argument occurrence in \(f_w\) is at depth \(d(w)\). Let
\(D=\max(\{1\}\cup\{d_a:a\in\al\})\).
Use the depth-zero compression from Theorem~\ref{th:dependent},
so a word of bounded depth \(d\) can be taken to have length
\(O_{\al}(1+d)\).

For a ground target only one projection needs to be considered.
For a target equivalent to a ground formula, substitute constants
first. The essentially nonground case is covered by
Theorem~\ref{th:dependent}. If no word of depth at most \(m\) works
uniformly, choose one finite frame \(F_0\) defeating all those
words by finite disjoint union. Every word of greater depth has
a shortest suffix \(v\) with \(d(v)>m\), and then
\(m<d(v)\le m+D\). After compression there are finitely many
candidate suffixes.

If framewise membership holds, one of these suffixes works on
every finite frame, with a possibly different prefix \(u\) on
each frame. Otherwise choose for each suffix a finite frame
defeating all its prefixes. The union of these frames with
\(F_0\) would defeat all words. For the uniform version one
simply takes the suffix of a uniform witness.

\subhead{The finite table}
Let \(\Delta\) be the subformula closure of the ground parts of
the basis, independent of \(h\). For any finite frame \(F\), put
\[
  S_F(u)=
    \{(\tau_\Delta(x),\,\mathbf 1_{f_{u,F}(P)}(x)):
               x\in F,\ P\subseteq F\}.
\]
Here \(x\in F\) abbreviates membership in its world set and
\(\tau_\Delta(x)\) is its ground type. A set \(S\) of type-bit
pairs will be called feasible in one of two senses:
\begin{align*}
 \text{uniformly}\quad&\exists u\ \forall F\text{ finite}
                   \quad S_F(u)\subseteq S,\\
 \text{framewise}\quad&\forall F\text{ finite}\ \exists u
                   \quad S_F(u)\subseteq S .
\end{align*}
There are only finitely many candidate sets for a fixed basis.
Write \(\gamma_S(p)\) for the disjunction of each type description
in \(S\) conjoined with the matching bit literal. For a suffix
\(v\) as above, put \(l=d(v)>m\). We claim that successful
extension by a prefix, in the chosen sense, is equivalent to the
existence of a correspondingly feasible \(S\) satisfying
\begin{equation}\label{eq:profile}
     \K\models \B^l\gamma_S(p)\ \longrightarrow\
                                (f_v(p)\leftrightarrow h).
\end{equation}
Sufficiency follows by taking the prefix or prefixes in the
definition of feasibility. For uniform validity use the finite
model property.

\subhead{Why the finite table suffices}
For the converse in the framewise case, take a finite reference
frame \(R\) containing, as disjoint components, a counterframe
for each infeasible \(S\). Add an arbitrary one-point component.
For every prefix \(u\), the set \(S_R(u)\) is feasible: otherwise
its chosen component would refute inclusion for this very prefix.

Suppose \eqref{eq:profile} fails for every feasible \(S\). Choose
one finite rooted tree countermodel for each failure. At each
vertex of level \(l\) record its \(\Delta\)-type and \(p\)-bit.
Make all possible grafts obtained by replacing the subtree there
by a disjoint copy of \(R\) pointed at a world of the recorded
type. Do this independently at all level-\(l\) vertices. The
records with no matching pointer may be skipped. Include all the
resulting finite graphs and \(R\) in one finite disjoint union.
The assumed success for \(v\) supplies one prefix \(u\) on that
union.

Now use the countermodel for \(S=S_R(u)\). By definition, every
record has a matching pointer in \(R\) and a valuation yielding
its prescribed bit after \(u\). One of the grafts is exactly this
choice of pointers. Use the valuations independently in the
different copies. No new outgoing edges were added to them.
The truth of the ground target at the root is unchanged, since
\(l>m\). Every ground subformula of the basis above the cut also
keeps its value, by induction from the matched types and closure
of \(\Delta\). The only other information used by \(f_v\) is its
argument at the cut, exactly the prescribed bits after the prefix.
This contradicts success on the graft. Branches ending before the
cut have no input occurrences to check there.

In the uniform case take \(S=\bigcup_F S_F(u)\) for a single
successful prefix. The same grafting argument, using separate
finite witnesses of the recorded pairs, proves
\eqref{eq:profile} directly.

\subhead{Space and effectiveness}
The uniform table is computable by the construction of
Theorem~\ref{th:regular} with only the ground types of the basis
and the argument bit. For each attainable set use a shortest
prefix reaching it. Its length is bounded by the size of that
fixed automaton. This proves the claimed linear bound including
the suffix. For the framewise table the finitely many feasibility
answers may be built into an algorithm for the fixed basis.
In either case one guesses a short word or the bounded suffix
and a table entry, then checks the corresponding equivalence or
\eqref{eq:profile} in polynomial space as before.
A uniform method computing the framewise table from the basis
would contradict Theorem~\ref{th:frame}. Hardness for a fixed
pair was proved in Theorem~\ref{th:dependent}.
\end{proof}

\section{When a single finite graph suffices}\label{sec:diamond}

There is an effective restriction under which the two quantifier
orders coincide even for arbitrarily many generators. We formulate
it in the empty-set convention. A \emph{positive diamond formula
in the argument} is built from \(p\) and arbitrary ground formulas
using \(\land,\lor,\D\). By conjugation, the corresponding truth
problem uses positive boxes in the argument. Ground tests in either
description can still use both modalities.

\begin{proposition}\label{pr:diamond}
For any finite family of positive diamond updates, one effectively
constructed finite frame detects all uniform killing words exactly.
No occurrence-depth hypothesis is needed. With ground tests in tree
notation both decisions are \(\exps\)-complete, already for two
updates with just one occurrence of the argument each, at depth one.
\end{proposition}
\begin{proof}
Let \(\Delta\) be the subformula closure of the ground tests, using
diamonds and negation inside them. Use all realizable ground types
as worlds, with an edge to every type allowed by the false diamonds
of the source. Call the resulting graph \(F_*\). Each type is
realized correctly: every true diamond has a witness because the
type was realizable, and false diamonds have none by construction.
Every model maps to this graph by its ground types. This map
preserves edges and all ground tests. With the full set of worlds
as input, positivity and the existential modalities therefore
preserve truth in the forward direction for every composition.
A word surviving somewhere survives on \(F_*\), and survival on
\(F_*\) is itself a counterexample. Monotonicity makes the full
input sufficient to test killing.

The graph has at most exponentially many vertices in the input
length. Searching for an empty subset from its full subset under
the updates uses exponential space. Hardness follows from
\eqref{eq:graph}. In particular the two lower bounds of
Theorem~\ref{th:words} differ in their use of universal and
existential tests on the argument.
\end{proof}

\begin{corollary}[Reversing the modality]\label{co:orientation}
In the truth convention consider two positive generators of
occurrence depth one, with arbitrary ground tests. If the argument
is read only under boxes, the two decisions coincide and are
\(\exps\)-complete. If it is read only under diamonds, the
uniform decision is \(\exps\)-complete and the framewise decision
is \(\pv\)-complete. In the latter fragment the gap is
\(\pv\)-complete as well. A constant number of occurrences suffices
for all these lower bounds, and one per formula suffices for
the space lower bounds.
\end{corollary}
\begin{proof}
The first assertion is Proposition~\ref{pr:diamond}. For the
second work before conjugation, so only boxes may read \(p\).
In \eqref{eq:graph} replace \(\D(A\land p)\) by
\(\D A\land\B(A\to p)\). This stronger requirement still extracts
a path and holds on every witnessing chain. It preserves even the
length bound.

Next apply the same replacement
\(\some Yp\mapsto\all Yp\) to all existential argument tests
of Sections~\ref{sec:tests} and~\ref{sec:two}. In a disjunction
over control roles perform the replacement separately for each
role. Ground tests are unchanged. The new updates are pointwise
below the old ones, so every old killing word still works by
monotonicity. On the finite model from a periodic tiling, there
is a single observer, one vertex of each control role and one
of each history role. These are precisely the roles requested
existentially. Every such successful request in that model has
a unique eligible child and remains successful. The data tests,
including the bit paths in Proposition~\ref{pr:boundedframe},
already use only boxes on the argument. The same is true of
the extra component for the gap. This proves all assertions
after conjugation.
\end{proof}

\subsection{Preserving unions and truth}

There is an intermediate case inside the diamond side of
Corollary~\ref{co:orientation}. The following result uses semantic
hypotheses and needs no depth restriction for its framewise part.

\begin{theorem}\label{th:union}
Suppose every \(f_a\) preserves binary unions and the full set
on every frame. For target \(\top\), framewise membership is
\(\mathsf{EXPTIME}\)-complete. On a frame of \(N\) worlds any
positive answer has a word of length at most \(N(N+1)/2\).
For a uniform-depth basis under these same hypotheses, uniform
membership is \(\exps\)-complete. The two completeness results hold
already for two operations with a single occurrence of the argument
under a single diamond.
\end{theorem}
\begin{proof}
Both hypotheses can be tested by ordinary modal validity, using
two independent letters for binary unions. Conjugate to killing
operations \(g_a\). They preserve binary intersections and the
empty set. They are monotone, so one need only kill the full set.
On a fixed finite frame with world set \(W\) put
\[
           D_0=W,\qquad D_{i+1}=\bigcap_{a\in\al}g_a(D_i).
\]
The sequence decreases. If the limit \(D\) is nonempty then
\(D\subseteq g_a(D)\) for every letter, so no word kills.

Suppose the limit is empty. The rank of a world is the first
positive \(i\) at which it disappears. Every rank below the
maximum is attained, since a stationary step would be final.
Binary intersection preservation implies
\[
          D_i=\bigcap_{|w|=i} g_w(W).
\]
Thus a world of rank \(i\) is eliminated by some word of length
\(i\), regardless of the initial set. Assume the alphabet is
nonempty, the other case being trivial.

To build a common word, keep a suffix \(v\) and a set of
representatives \(R\subseteq W\) with the invariant
\[
     g_v(P)\ne\varnothing \quad\Longrightarrow\quad
                      P\cap R\ne\varnothing
               \qquad(P\subseteq W).
\]
Initially use the empty suffix and \(R=W\). If \(|R|=k>0\), its
least rank is at most \(N-k+1\), since all lower ranks occur
outside \(R\). Choose a word \(u\) of this length or shorter
eliminating a representative of that rank. For each
\(x\in R\cap g_u(W)\), intersect all \(P\) with \(x\in g_u(P)\).
This intersection is nonempty: the family is finite and nonempty,
\(g_u\) preserves binary intersections, and \(g_u(\varnothing)\)
is empty. Choose one point of the intersection. The chosen points
form \(R'\) of size at most \(k-1\). If \(g_{uv}(P)\) is nonempty,
then \(g_u(P)\) meets \(R\), hence \(P\) meets \(R'\). This is
the invariant for \(uv,R'\). At termination the suffix kills.
Summing the costs proves the bound.

A finite obstruction is consequently equivalent to a nonempty
interpretation of \(p\) satisfying
\(p\to\bigwedge_a g_a(p)\) globally. Filtration preserves this
condition, so global modal satisfiability gives the exponential
time bound \cite[Theorem~23]{bv}. For hardness use the reduction
from global satisfiability in the proof of Theorem~\ref{th:shift}. Its killing
operation has the form
\(M\land\Phi^*\land\D M\land\B(M\to p)\), which preserves binary
intersections and the empty set. As second letter use
\(\D M\land\B(M\to p)\), a pointwise larger map. The two
operations are distinct on a frame with a nonmarked predecessor
of a marked world. Replacing the second by the first at any
position can only help killing. This proves hardness with the
single-occurrence restriction. Uniform hardness
follows from the box modification of \eqref{eq:graph} in
Corollary~\ref{co:orientation}, which also preserves intersections
and the empty set. Theorem~\ref{th:regular} gives the upper bound.
\end{proof}

The preservation of the full set cannot just be dropped from
this argument. On a two-point set take two conjugated constant maps with
distinct singleton values. Their images of the full set have
empty intersection but no composition kills. This example concerns
the conjugated operations and illustrates the need for the
empty-set condition there. In contrast the two extra roles
in Section~\ref{sec:two} giving the gap on their own already
satisfy the hypotheses after conjugation.

\subhead{Size of the frame bound}
For partial deterministic automata the quadratic phenomenon is
classical, see \cite[pp.~12:3 and 12:14]{partial} and the work of
Rystsov cited there. Here is a direct asymptotically sharp example
with ground labels and an unrestricted finite alphabet. On
\(m\ge2\) main worlds numbered \(1,\ldots,m\), take one operation
deleting the bit at position one and leaving all others unchanged,
and one operation for each adjacent transposition of the bits.
The weight of a set \(P\) is \(\sum_{i\in P}i\).
A step decreases it by at most one. From the full set, repeatedly
move the leftmost remaining one to position one and delete it.
The minimum killing length is exactly \(m(m+1)/2\).

Realize this dynamics on a complete directed graph of main worlds
with loops. Use just \(s=\lceil\log_2 m\rceil\) extra worlds,
forming one chain with heights \(0,\ldots,s-1\). Give the main
worlds distinct codes by adding edges to the corresponding subsets
of chain vertices. Define \(Q_i\) by \(\D^s\top\) and its full
bit pattern of \(\D L_j\) for \(0\le j<s\). The tests are disjoint
on all frames. At \(Q_i\), to copy from position \(l\) use
\(\all{Q_l}p\). For deletion at position one and at all untyped
worlds give zero. Each update preserves intersections and the empty
set on every frame, and the extra worlds disappear on the first
step. Thus the leading coefficient \(1/2\) in the upper bound
cannot be improved, since \(N=m+s\). Conjugation transfers
the example to the truth convention.

\section{How many unary operations are generated?}\label{sec:finite}

We ask about the set of unary operations in the clone. Counting
terms of all arities together would include infinitely many
projections for a trivial reason.

\begin{theorem}\label{th:finite}
Finiteness of the unary part of a clone generated by a finite
list of uniform-depth unary operations is \(\exps\)-complete.
The lower bound holds for two positive generators of occurrence
depth one. For each of them all argument occurrences may be
placed under boxes, using unrestricted ground formulas.
\end{theorem}

\begin{proof}
For the upper bound modify the states of
Theorem~\ref{th:regular} to store a ground type and \emph{two}
output bits, obtained from two input valuations on the same
pointed frame. Use a single choice of child records for both
sets of modal obligations. The same grafting proof applies,
and initially every pair of input bits is possible at every
realizable type. A word represents an essentially nonground
operation if and only if a record has different output bits.
Weight a letter by its depth, taking zero for a ground letter.

If two essentially nonground words have different total weights
they cannot be equivalent. In an unravelling each reads the input
only at its own level. Starting with two valuations distinguishing
the first one, change just its level from the first valuation to
the second. The other word cannot see that change. Thus unbounded
weights at accepting states imply infinitely many operations.

Conversely, suppose the accepting weights are bounded by \(M\).
Every word of weight greater than \(M\) has a shortest suffix
crossing \(M\), of weight at most \(M+D\), with \(D\) the maximum
of one and the letter depths. This suffix ignores its argument,
so the whole word equals the suffix. Compression of depth-zero
blocks bounds the lengths of representatives of all words.
Unbounded accepting weights in the finite graph are equivalent
to a reachable cycle of positive weight from which acceptance is
reachable. The exponential-space implementation of
Theorem~\ref{th:regular} suffices to search for it.

\subsection*{A succinct test for forbidden factors}

For hardness, fix a deterministic exponential-space decider.
As in Lemma~\ref{le:graph}, encode its configurations on
\(S=2^m\) cells, with \(m\) polynomial in the input length.
We first construct a succinct nondeterministic automaton \(N\)
over two symbols, accepting forbidden factors. It will have a
single initial state, a bounded number of transition choices per
letter, and a finite bound on the length of every path, even
from an arbitrary state. There are arbitrarily long words avoiding
the forbidden factors if and only if the machine accepts.

To see this, first use a fixed finite alphabet of cells and a
separator. Seek an infinite stream of configurations separated
by \(\#\). Give every cell an additional fixed number \(c\) of
counter bits. In tape order these form a binary counter with
\(cS\) bits, least significant bits first. Choose \(c\) so large
that the total number of ordinary configurations is less than
\(2^{cS}-1\). This is possible since the machine and its alphabet
are fixed.
\begin{itemize}
\item From a nonhalting configuration take a legal step and
increment the counter, forbidding overflow.
\item A rejecting configuration has no next configuration.
An accepting configuration must be followed by the prescribed
initial configuration with counter zero.
\end{itemize}
Every infinite run must reset, since the counter strictly increases
until a reset. After a reset the deterministic computation on the
given input must accept. Conversely an accepting run can be
repeated, since a halting decider cannot repeat an ordinary
configuration before halting.

The forbidden factors are \(S+1\) successive cells without a
separator, two successive separators with fewer than \(S\) cells
between them, a malformed complete block between separators,
and a pair of successive complete blocks violating the rules above.
For the last two tests take blocks of exactly \(S\) cells.
Each test uses at most \(2S+3\) symbols. The format tests use
a position counter and a finite head-count flag. For the last
test one guesses a cell index while reading the first block,
stores its triple, its counter digit and the carry into it,
and compares the expected symbol with the corresponding cell of
the second block. Carry is accumulated by a finite conjunction
flag on the lower digits. The head status recorded over the
first block specifies which comparison to perform. A reset
comparison uses the input-address tests of Lemma~\ref{le:graph}.
Overflow and a rejecting head are separate error flags.
These scans need polynomially many state bits with polynomial-size
Boolean tests for every update bit and a constant number of
nondeterministic choices per step. A length counter forbids
transitions beyond the stated bound from any state. Use an
initial choice on the first input letter instead of empty moves,
and permit accepting states to be terminal.

For a binary alphabet use fixed-length distinct codewords of
length \(l\) with \(11\) only at their starts, for instance the
code used in Section~\ref{sec:mixed} below. Forbid each binary
factor of length \(3l\) absent from all concatenations of codes,
and forbid the concatenations encoding the previous forbidden
factors. In an infinite avoiding word the first rule supplies a
marker and forces all later markers exactly \(l\) apart, with
legal blocks between them. The resulting infinite decoded suffix
avoids the old factors. Conversely an encoded avoiding word has
no forbidden factor, since an encoded factor must start at a
marker. This fixed-size recoding retains all succinctness and
bounded-length properties, increasing the counter bound as needed.
Arbitrarily long avoiding words give an infinite one by the
finitely branching tree of their prefixes. This proves the
claimed equivalence.

\subsection*{A universal test at each position}

Use main worlds and auxiliary worlds carrying states of \(N\).
At every main world start the forbidden-factor test on the current
letter of the path and also require a live main successor.
An auxiliary world continues one of these tests. All available
nondeterministic choices must be safe.

Here are precise implementation details. Use disjoint ground
roles for the main sort and for auxiliary sorts indexed by the
\emph{incoming} letter and branch number. Within each auxiliary
sort encode the state bits by extra independent marker paths,
as in \eqref{eq:graph}. On a letter \(\alpha\), for each enabled
branch \(i\) of the current state, compute its next state by the
Boolean tests above. A transition entering an accepting state
contributes the constant zero. Otherwise require a nonempty
collection of successors of sort \((\alpha,i)\), all encoding
the computed state, and require \(p\) at all of them. The ground
check on each bit uses the computed Boolean value at the present
world and a box requiring the matching bit at all successors of
that sort. Disabled branches contribute one. Conjoin these
conditions over the fixed list of branch numbers. At a main
world use the initial automaton state and in addition the
nonempty universal main-successor test on \(p\). Give zero to
malformed auxiliary states, accepting states and untyped worlds.
All occurrences of the argument are positive under one box.
The construction has polynomial tree size, since the individual
update-bit formulas have polynomial size. The number of argument
occurrences is bounded for a fixed decider.

Read a word from its outermost operation inwards. A true main
output implies that no forbidden factor occurs: follow a main
path to its proposed start and the enabled branches of any
accepting run until the rejecting test of that branch. More
explicitly, a transition into an accepting state forces zero at
its source, which propagates back through the mandatory nonempty
successor tests. The main rule also forces the output to be zero
on empty input. Conversely any avoiding word has a live main
output on full input on the finite graph realizing all transitions,
with a looping main world. Provide a separate target copy for
each possible incoming letter and branch number. Missing outgoing
edges at sinks can be padded by an untyped serial component.
Induction on the remaining letters gives the asserted survival,
since no tested run reaches acceptance within the available word.
Therefore each avoiding word yields an essentially nonground
operation.

After the automaton path bound plus one steps every auxiliary
output is independent of the argument on every frame: a dependency
would follow an actual automaton transition at every step, enforced
by the state checks. If avoiding words have bounded length, every
sufficiently long main output is also constantly zero. Thus
acceptance of the decider is equivalent to infinitude. Deterministic
exponential space is closed under complement, giving hardness for
finiteness as stated.
\end{proof}

\section{Mixing two depths in positive formulas}\label{sec:mixed}

The regular-language algorithm uses the fact that one update
has a single cut at which the whole earlier computation is read.
We now give a different construction showing that this hypothesis
has substantial force, even for monotone operations. Ground parts still admit arbitrary Boolean operations.

\begin{theorem}\label{th:mixed}
Fix any two integers \(0\le a<b\). For two positive unary
generators whose argument occurrences have depths in
\(\{a,b\}\) and target \(\top\), the uniform problem is
\(\sv\)-complete and the framewise problem is \(\pv\)-complete.
The sets \(\mem\) and \(\neg\fin\) are recursively inseparable, and
\(\fin\land\neg\mem\) is \(\pv\)-complete.
\end{theorem}

The construction compares two strings by inspecting the same
marked path at different speeds. A given finite frame puts a
bound on how long the common prefix can be before the first
difference is seen. Frames of arbitrary size have no such common
bound.

\subsection{A constrained word comparison}
Fix an integer \(N\ge1\). A domino is an ordered pair of nonempty
strings over a finite alphabet. A regular language specifies the
legal nonempty lists of dominoes. Write \(u,v\) for the concatenated
top and bottom strings of a list. A match means \(u=v\), and
\(\ell(u,v)\) is their common prefix length, possibly the full
length of the shorter string.

\begin{lemma}\label{le:prefix}
From a deterministic computation with accepting and rejecting halts
one can effectively obtain dominoes and a regular constraint, with
each domino's longer side at most \(1+1/N\) times the shorter,
such that
\begin{enumerate}
\item acceptance gives a match,
\item rejection gives no match and a finite bound on
\(\ell(u,v)\) over all legal lists,
\item divergence gives no match and unbounded \(\ell(u,v)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use a deterministic one-tape machine with a left boundary. Describe
each configuration by a finite word, with the scanned symbol paired
with the state and a right boundary marking the end of the currently
represented tape. Use local replacement rules. For instance a right
move replaces \((q,x)y\) by \(x'(q',y)\), where the parentheses
denote one marked letter. At the right boundary replace
\((q,x)\dashv\) by \(x'(q',\text{blank})\dashv\). Left moves are
the reversed local pattern, and a stationary move changes one letter.
Use a one-sided machine that respects the left boundary. A rejecting
halt has no rule. On acceptance change the marked symbol to a
cleanup state which absorbs one cell on its right until the right
boundary, then one cell on its left until the left boundary, and
replace this final configuration by a fixed accepting word \(z\).
The last replacement can simply relabel the marker, retaining the
two boundaries. The two cleanup directions have different states.
Thus all reached nonterminal words have a unique next step, the
length change is at most one, and \(z\) is reached precisely upon
acceptance. The initial word is \(w\).

Prefix every configuration, including \(w,z\), with \(N\) fixed
padding symbols. Extend every local rule by keeping \(N\) preceding
letters as identical left context on both sides, listing all possible
contexts. This changes neither the run nor its determinism on
reached words. The shorter side now has length at least \(N\).
Let \(C\) be the copy dominoes \((x,x)\) for single configuration
letters, and \(R\) the rule dominoes. Let \(\#,\$\) be fresh.
Choose \(s=N(|w|+1)\), \(t=N(|z|+1)\).
Use the regular language
\begin{equation}
  (\$^s,\$^sw\#)\quad
     \big(C^* R C^*\,(\#,\#)\big)^*
     \quad (z\#\$^t,\$^t).
  \label{eq:grammar}
\end{equation}
Every displayed pair at the ends is a single domino. These too
satisfy the ratio bound. Each middle block gives one genuine rewrite
from its top configuration to its bottom configuration, with one
and only one rule application. Separators force a match precisely
when these steps form a run from \(w\) to \(z\).

An infinite run gives arbitrarily long common prefixes by taking
successively longer initial runs. If the run rejects at \(w_q\)
after \(w_0=w,\ldots,w_q\), agreement through the fixed string
\(\$^s w_0\#\cdots w_q\#\) would force each of these configurations
as a top block, in order. Stopping with \(z\) cannot match a reached
configuration of this run. Taking a further block from \(w_q\)
would require a rule at the rejecting halt. More explicitly, the
bottom forces \(w_0\#\), and each matched top block forces the next
bottom block by the unique rule. Thus the length of the displayed
string already bounds every common prefix in this case.
\end{proof}

\subsection{Two positions on the same path}\label{sec:positions}

Set \(D=b-a\) and choose \(N\ge1\) in Lemma~\ref{le:prefix}
so that \(ND\ge a\). Decorate the rule domino in each middle block
of \eqref{eq:grammar} with one of two colors, alternating from
block to block. Take both decorated copies as separate letters of
the domino alphabet. This is a regular restriction and changes
neither concatenated string. The first and last dominoes have
their own distinct names. Write \(t\) for a named domino, and
\(v_0(t),v_1(t)\) for its sides.

Choose a sufficiently large even multiple \(B\) of \(D\). The
additional size requirement for binary coding will be specified
below. Let
\[
  L=\begin{cases}
           Ba,&a>0,\\
           BD/2,&a=0 .
     \end{cases}
 \qquad\text{with } L>D.
\]
We represent one letter by \(L\) path steps. For a domino with
side lengths \(d_0,d_1\) put \(s=\min(d_0,d_1)\). Assign to each
side \(r\in\{0,1\}\) a schedule of \(m_t=Bs\) jumps of sizes
\(a\) or \(b\), with total displacement \(Ld_r\). When \(a>0\),
the required number of long jumps on side \(r\) is
\[
             \frac{Ba(d_r-s)}{D}\le Bs.
\]
When \(a=0\) it is \(Bd_r/2\le Bs\). The counts are integral
and satisfy the bounds by the ratio condition. Take long jumps
first. Write \(h_{t,r,i}\) for jump \(i\), starting with \(i=0\),
and \(l_{t,r,i}=\sum_{j<i}h_{t,r,j}\) for its starting offset.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.09cm,y=.77cm,>=Stealth,font=\small]
\draw[gray] (-.25,0)--(8.4,0);
\foreach \x in {0,1,...,8}\fill[ink] (\x,0) circle (1.5pt);
\foreach \x in {0,1,2,3}{
 \draw[->,ink,thick] (\x,.04) to[bend left=38] (\x+1,.04);
}
\foreach \x in {1,3,5,7}{
 \draw[->,ink,thick] (\x,-.04) to[bend right=32] (\x+2,-.04);
}
\fill[ink] (9,0) circle (1.5pt);
\draw[gray] (8.4,0)--(9,0);
\foreach \x in {1,5,9}{
  \draw[ink] (\x-.075,-.12) rectangle (\x+.075,.12);
}
\node[anchor=south] at (2,.5) {one letter};
\node[anchor=north] at (5,-.58) {two letters};
\node[anchor=north] at (0,-.1) {\(0\)};
\node[anchor=south] at (5,.13) {\(D+L\)};
\node[anchor=south] at (9,.13) {\(D+2L\)};
\end{tikzpicture}
\caption{For \(a=1,b=2,B=4\), the two schedules start at 0 and
1. The squares show possible mark positions. The two readers
inspect the same positions, even though their speeds differ.}
\label{fig:heads}
\end{figure}

A path role records an ordered pair \(\lambda=(\xi,\zeta)\) of
distinct proposed symbols, a residue modulo \(L\), a mark bit,
and finitely many jump choices described below. The proposed
symbols range over the string alphabet and an extra end symbol
\(\dagger\). An allowed path step preserves \(\lambda\) and
increments the residue modulo \(L\). The mark and jump choices
are unrestricted in defining a step. Write \(A^j\varphi\) for
\(j\) such steps with nonempty universal tests, starting at the
current known residue. Use \(A^0\varphi=\varphi\).
All path restrictions are ground formulas.

Reader 0 starts at position zero, reader 1 at position \(D\).
Letter number \(j\) of either string uses the same mark position
\(D+Lj\). Thus a domino begins at residue 0 for reader 0 and
residue \(D\) for reader 1. Its respective look-ahead offsets for
the first sample are \(o_0=D\) and \(o_1=0\). At the beginning
of a domino the residue unambiguously identifies the reader.
Inside a domino the two residues may coincide. We next specify
how to enforce the correct schedule even there.

\subsection{Local rules for reading a domino}

For each \(t\) and \(0<i<m_t\), the path role stores a choice
\(H_{t,i}\in\{a,b\}\). Introduce all combinations as disjoint
ground roles. At the start of side \(r\) require, when advancing
through this entire domino, the following ground formula:
\begin{equation}
         Q_{t,r}=
            \bigwedge_{0<i<m_t}
               A^{l_{t,r,i}}(H_{t,i}=h_{t,r,i}).
             \label{eq:promise}
\end{equation}
This test fixes each intermediate move on every possible
continuation. It can inspect as many positions as necessary without
adding any occurrence of \(p\).

Write \(Z\) for the mark and \(\gamma_0=\xi,\gamma_1=\zeta\).
For \(v=v_r(t)\) of length \(d_r\), with letters numbered from
zero, set
\begin{align*}
 C_j(o)&=\bigwedge_{0\le i<j} A^{o+Li}\neg Z,\\
 M(v,o,\gamma)&=\bigvee_{\substack{0\le j<d_r\\v_j=\gamma}}
                        (C_j(o)\land A^{o+Lj}Z).
\end{align*}
The instruction for the first jump of domino \(t\) at the initial
residue of side \(r\) is
\begin{equation}\label{eq:read}
     M(v,o_r,\gamma_r)\ \lor\
       \big(C_{d_r}(o_r)\land Q_{t,r}\land A^{h_{t,r,0}}p\big).
\end{equation}
It gives zero at any other residue. Instruction \(i>0\) on any
path role reads the stored choice and applies \(A^{H_{t,i}}p\).
An end instruction \(Y\) gives \(A^{o_r} Z\) at a starting residue
with \(\gamma_r=\dagger\), and zero otherwise.

These rules read a domino in path order when its instructions
are applied in \emph{reverse} order. If a reader has already found
a match, the first disjunct of \eqref{eq:read} makes subsequent
moves of that reader immaterial. This detail will allow the two
schedules to share one path.

\subsection{Checking both readers}

A complete test consists chronologically of \(Y\), the reversal
of the full jump list for a legal decorated domino list,
a joining instruction \(J\), and a terminal \(X\). The language
of the middle instructions is regular by substitution of fixed
words and reversal. Use the observer and finite control of
Section~\ref{sec:tests}, with a deterministic automaton recognizing
the sequence between \(Y\) and \(X\), including \(J\).
On \(Y\) reset it to its start state, and on \(X\) return it to
an extra inactive, nonaccepting state. From inactivity all letters
other than \(Y\) preserve inactivity. As before each control state
has its own role. On nonreset letters transfer a true bit along
each possible transition by an existential test. On \(Y\) give
one to the start role and zero to the others. On \(X\) give the
inactive role the existential observer bit and clear the other
control roles.

Every control and observer link here reads at depth \(b\). Use
\(b-1\) successive idle roles and then the intended endpoint,
with the same existential or nonempty universal convention as
before. Use private intermediate vertices in a realizing graph.
Every observer requires the nonempty universal test on old observer
bits. On \(X\) require in addition either a nonaccepting control
bit or a live joining point, both by existential links of length
\(b\). After a reset, missing control edges can only lose true
states. A failed complete test cannot be excused by the control.

The point of \(J\) is to see the two old reader bits at depths
\(a\) and \(b\) on the same path. For \(a>0\) use a separate
joining role with update
\begin{equation}
     \bigvee_\lambda
       \some{I^{a-1}R_{\lambda,0}}
           \big(p\land E_\lambda^D p\big).
             \label{eq:join}
\end{equation}
Here \(I\) is the idle role, \(R_{\lambda,0}\) the path role
union with pair \(\lambda\) and residue zero, and \(E_\lambda^D\)
the existential version of the \(D\) restricted steps starting
there. For \(a=0\) the joining points are the path worlds at
residue zero themselves. At \(J\) use \(p\land E_\lambda^D p\)
at these worlds. No other instruction needs a separate joining
value. All unused table entries, including path entries at \(X\)
and all idle entries, give zero.

\begin{lemma}[Soundness of a successful comparison]\label{le:firstmark}
If the joining value for a complete test is one, its two strings
differ. On a frame of \(n\) worlds their first difference after
appending \(\dagger\) to each, numbered from zero, has index
less than \(n\).
\end{lemma}
\begin{proof}
Fix the path segment chosen by the join and from its last point
continue by a fixed successor choice for each path world whenever
possible. Each nonempty universal jump that is true forces the
chosen path to extend the required distance and forces the requested
bit at its endpoint. This holds for reader 0 even on the initial,
existentially selected segment because all its steps are allowed.

In \eqref{eq:read} either the reader finds its first marked
sample in the present domino at a position with its proposed
symbol, or it skips an entirely unmarked block. In the latter case
\eqref{eq:promise} ensures by induction over the jumps that the
next domino starts at the correct displacement \(Ld_r\).
Zero-length jumps, when allowed, simply use the old bit at the
same point. At the end a reader can succeed only by reading
a marked end symbol. Both readers therefore find the first mark
on the \emph{same} sample sequence, starting at the second point
tested in the join and advancing \(L\) steps at a time. Since
their proposed symbols differ, the two letters there differ.

The first mark bounds the earliest disagreement from above. On
a finite frame the sample sequence follows a partial function.
If a point repeated before or at the first mark, either the mark
would have occurred earlier or the repetition would preclude it.
Thus the first mark has index less than \(n\).
\end{proof}

\begin{lemma}[Consistent jump choices]\label{le:no-conflict}
For any nonmatching legal list, a finite marked path makes the
join true. For lists whose common prefix lengths are bounded,
a single finite family of paths suffices.
\end{lemma}
\begin{proof}
Let \(j\) be the first differing index after adjoining the end
symbols. Take the two differing symbols as \(\xi,\zeta\). Use
a path numbered from zero with the prescribed residues, put its
only mark at \(D+Lj\), and continue it by an unmarked cycle of
length \(L\) after a sufficiently long initial segment.
Each reader traverses completely just the dominoes whose side
ends at or before the cut immediately preceding letter \(j\).
The next side takes the first disjunct of \eqref{eq:read}, or the
reader reaches \(Y\) and checks \(\dagger\).

For every completely traversed side prescribe all choices in
\eqref{eq:promise} at their specified positions. We must show
that a position is never asked to give two different values for
the same \(H_{t,i}\). Equal-length sides have identical jump
schedules. On a given side the schedule is independent of the
occurrence of \(t\), so only a conflict between readers for an
unequal domino needs consideration.
\begin{enumerate}
\item The initial domino occurs once and its second side is longer.
With long jumps first the second reader is at least \(D\) positions
ahead of the first at each corresponding jump. The two requested
positions are different.
\item The last domino occurs once. Both sides cannot be completely
traversed, since \(j\) is a differing index and the two strings
cannot both have ended by then.
\item An unequal rule domino lies in a middle block. Consider
one completely traversed top occurrence in block \(i\) and one
completely traversed bottom occurrence in block \(i'\), numbering
blocks from zero. In the common string prefix the former lies
after \(i\) separators \(\#\), the latter after \(i'+1\), because
of the initial bottom word \(w\#\). If the two counts differ,
at least one full separator lies between the two intervals in
the common prefix. Measured in path steps there is a gap of at
least \(L\) between the closed position intervals before translating
the bottom by \(D\). Since \(D<L\), even their endpoints cannot
coincide after translation. If the counts agree then \(i=i'+1\).
The two rule names have different colors by construction, so their
choice fields are distinct.
\end{enumerate}
This proves consistency, also for schedules containing zero jumps.
Assign unused fields arbitrarily. All constraints for the clear
sides and both first marked samples hold, so the join succeeds.

For \(j\) bounded, the number of fully traversed dominoes on
each side is bounded by \(j\), since both strings of every domino
are nonempty. The requested positions and ground look-ahead
on the traversed prefix are bounded in terms of \(j\) and the
fixed domino system. For example one can continue past
\(D+L(j+1+\max_{t,r}|v_r(t)|)\) before closing the cycle.
Only finitely many assignments of the finite role alphabet on
these prefixes exist. Taking all of them that are needed gives
the stated finite family.
\end{proof}

\subsection{A binary alphabet at the prescribed depths}

We include the details because replacing an instruction by several
applications of a binary generator could otherwise introduce extra
occurrence depths. The coding changes only which microinstruction
is requested, never the number of jumps executed in a record.

For each domino with shorter side \(s\) use \(s\) records, each
emitting \(B\) consecutive instructions in the reversed jump list.
The record names are the domino and the record number. Their total
number is independent of \(B\). Add an initial record ending with
\(Y\) and a terminal record beginning with \(J,X\), filling unused
places arbitrarily. Choose \(B\) large enough for an injective
binary code of these names in length \(B\), subject to the earlier
divisibility conditions. Use blocks beginning with \(11\), ending
in zero, and having all remaining ones isolated away from the
marker. For example use three initial bits \(110\), an encoding
by pairs \(00,10\), and final zeros. In a concatenation the only
occurrences of \(11\) are the block starts.

A window of \(3B\) most recent bits identifies the position in
the current block and the full preceding block. Indeed the
completed markers determine the phase modulo \(B\) even at the
first bit of a new marker. Output the instruction in the
\emph{preceding} record at the current position. This defines a
function on legal windows, and it can be extended arbitrarily to
all other windows. Prepending several full dummy blocks and
appending one more block therefore realizes any complete test as
a contiguous segment. All initial or trailing instructions are
permitted in the control construction.

Use the positive two-role-per-position history mechanism of
Section~\ref{sec:two} for this window. Read its links and all
window requests through \(b\)-step links with idle intermediate
roles. Its first roles use the \(b\)-step observer gate. The
argument proving correct partial readings after warm-up is
unchanged. Since all instructions are positive, missing readings
can only decrease the output. To avoid a trailing sequence after
a desired terminal \(X\), stop at the second bit of the last
block, the moment when that \(X\) is output. We have obtained two
formulas whose only argument depths are among \(a,b\). If desired,
add positive dummy occurrences under a false conjunct.

\begin{proof}[Proof of Theorem~\ref{th:mixed}]
In the accepting case choose a matching list. By
Lemma~\ref{le:firstmark} its complete test extinguishes every
observer on every frame. This holds after warm-up independently
of the initial history by the monotone upper bound. Append more
than a window length of arbitrary bits. The observer gate prevents
revival, the history clears and every original role requires a
now absent positive reading. Thus the word kills uniformly.

If the computation diverges, then on a given finite frame choose
a list with common prefix longer than the frame size. The same
argument kills on that frame. In either nonaccepting case each
individual finite binary word can be defeated. Start with one
looping observer (its link has length \(b\)), an exact finite control,
and an exact common prehistory. For every complete test occurring
in the decoded word attach a path and joining point from Lemma~\ref{le:no-conflict}
to that observer. Incomplete tests are excused by the control.
The observer stays live throughout, by induction. All required
links are realized with the indicated endpoints, all path steps
stay within path roles, and the role markers may be added since
the underlying graph is serial. This rules out uniform killing.

In the rejecting case the common prefix has a uniform finite bound.
By Lemma~\ref{le:no-conflict}, a fixed finite collection of paths
now suffices for \emph{all} input words. This refutes
framewise killing. The construction thus sends acceptance to
\(\mem\), rejection to \(\neg\fin\), and divergence to
\(\fin\land\neg\mem\), with converses in all three cases.

Acceptance and rejection form recursively inseparable enumerable
sets. Indeed, apply a proposed separator to programs on their own
indices and let a program reject when predicted to accept and
accept otherwise. Each of acceptance and rejection is
\(\sv\)-complete by directing a simulated halt to the specified
outcome. Divergence is \(\pv\)-complete. The upper bounds follow
from enumeration of words, enumeration of finite frames and closure
of \(\pv\) under finite intersections.
\end{proof}

\begin{corollary}[Only one generator needs two depths]\label{co:singlemix}
In Theorem~\ref{th:mixed}, one of the two positive generators
may have occurrence depth exactly \(b\). Only the other generator
needs both \(a\) and \(b\).
\end{corollary}
\begin{proof}
We arrange that every instruction which needs the shorter jump is
emitted on input bit one. The adjustability of the ratio in
Lemma~\ref{le:prefix} is useful here.

Choose \(N\) so large that
\((a/D+1/3)/N\le2/3\), and take \(B\) a sufficiently large
multiple of \(3D\). Put \(L=B(a+D/3)\), with \(L>D\).
Use record codes beginning with \(1001\), followed by an injective
encoding of the names by pairs \(01,11\), then enough ones to
fill the block. The only \(00\) starts at position two, numbering
from one. As before a \(3B\)-bit window recovers the phase and the
preceding record. There are finitely many record names independently
of \(B\), so at most \(B/3\) positions in each block can possibly
be zero, by choosing \(B\) large enough. Reserve all such positions,
using the same reservation for every block.

In the reversed jump program for a domino, require both schedules
to use a long jump at each reserved tick. The prescribed number
of long jumps on side \(r\) is
\[
  \frac{Ld_r-Bsa}{D}
      =\frac{Bs}{3}
          +B\left(\frac aD+\frac13\right)(d_r-s).
\]
It is integral and lies between \(Bs/3\) and \(Bs\).
Place all reserved long jumps first in the allocation, then use
as many as needed of the remaining positions in a common order
on the two sides. The longer side has a pointwise greater or
equal jump schedule. Thus the proof of Lemma~\ref{le:no-conflict}
continues to hold, including its initial-domino argument.

At a reserved jump instruction use \(A^b p\) directly instead
of any case split on stored choices. In the first jump rule change
only the continuation in this way. The ground tests are unchanged.
The joining instruction is at the first position of a record,
always one. Use \(Y\) for filler instructions. Assign an instruction
with only depth \(b\) to every unrecognized window ending in zero.
All history and control reads already have depth \(b\).
Consequently the formula for input zero has only that depth,
including on ill-formed histories. Every prescribed comparison
remains available, and every decoded word remains covered by
the control argument.
\end{proof}

\section{Two fixed positive operations}\label{sec:fixedpair}

A fixed single generator reaches at most one ground target up to
equivalence (Section~\ref{sec:targets}). For a fixed uniform-depth
basis, Theorem~\ref{th:fixed} gives decidability for all targets.
With two depths and two fixed operations, the ground target alone
can encode the input to a universal machine.

\begin{theorem}\label{th:fixedpair}
For every \(0\le a<b\) there is a fixed pair of positive unary
generators using only depths \(a,b\) for which membership of
ground targets is \(\sv\)-complete uniformly and \(\pv\)-complete
framewise. The pair is the same in both assertions. The uniform
yes instances and the framewise no instances are recursively
inseparable, and the gap is \(\pv\)-complete. The first generator
can be chosen to use only depth \(b\).
\end{theorem}

\begin{proof}
Fix a universal machine with accepting and rejecting halts. Its
input \(x\) determines the initial configuration \(w_x\); the
rule set and the cleaned-up accepting configuration \(z\) are
fixed. We use the positive updates directly here, with a variable
ground target. Conjugating both operations and complementing the
target would give the equivalent dual formulation.

\subsection*{A fixed alphabet for the initial word}

Choose a fixed \(N\ge3\) satisfying the schedule inequalities in
Corollary~\ref{co:singlemix}. Put \(m=|w_x|+1\), so \(m\ge4\).
The initial domino in \eqref{eq:grammar} is now
\[
           (\$^{Nm},\ \$^{Nm}w_x\#).
\]
Split it into \(m\) successive dominoes of side lengths \(N,N+1\),
in the indicated order on each side. All these dominoes come from
one fixed finite alphabet of initial pieces. More precisely, allow
every bottom word of length \(N+1\) over the fixed enlarged alphabet,
with top \(\$^N\), and two color copies of each. The new regular
constraint allows an arbitrary nonempty sequence of these pieces
in place of the old initial domino. We will force exactly the
intended sequence by the target.

One subtlety is that two initial pieces now may use the same
jump field. Number the pieces from zero. The positions at the
start of piece \(q\) on top and \(t\) on the bottom are
\(LqN\) and \(D+Lt(N+1)\). At corresponding intermediate jumps
the additional bottom displacement relative to the top is between
zero and \(L\). This uses the pointwise ordered schedules and
their total length difference \(L\), the same for all these pieces.
Since \(0<D<L\), a collision can occur only if
\[
                         qN=t(N+1)+1.
\]
For each \(q\) there is at most one such \(t\), and \(t<q\).
Color the pieces in increasing order, avoiding the color of that
earlier piece whenever it exists. This effective two-color rule
prevents all conflicting requests. The rest of the proof of
Lemma~\ref{le:no-conflict} still applies because the concatenated
initial pair is unchanged and the initial names are disjoint from
the other names. For the prescribed colored sequence, all three
conclusions of Lemma~\ref{le:prefix} are unchanged.

\subsection*{Remembering which initial sequence was used}

The chronology of a comparison test places the jump instructions
of the initial pieces \emph{last} among the jumps. Let \(\Sigma_s\)
consist of their named microinstructions together with \(J,X\).
Write \(\omega_x\) for the chronological word of the prescribed
colored initial pieces, followed by \(J,X\). Every element of
\(\omega_x\) belongs to this fixed alphabet, and the legal full
test has at least one preceding jump instruction outside the
alphabet, supplied at a minimum by the final domino in
\eqref{eq:grammar}. Because the microinstructions identify
their piece and jump number, the suffix determines the complete
colored initial list.

Introduce a register role \(R_\circ\) and one role \(R_e\) for
each \(e\in\Sigma_s\), with union \(R\). In this proof write
\(\langle T\rangle_b\) for \(\some{I^{b-1}T}\), with \(I\) the idle
role. Any letter outside \(\Sigma_s\) sets the register to
\(R_\circ\), that is, gives exactly this role bit one. A letter
\(e\in\Sigma_s\) sets its value by \(R_e\land\langle R\rangle_b p\)
on the register worlds. Thus if
\[
   \rho_\eps=R_\circ,\qquad
   \rho_{\omega e}=R_e\land\langle R\rangle_b\rho_\omega ,
\]
the register at the end of a well-formed test is exactly the
ground predicate \(\rho_\omega\) of its actual final instruction
word over \(\Sigma_s\). This equality holds on arbitrary frames.
Different words are distinguishable on a finite frame. Use a
single chain for \(\rho_{\omega_x}\) in reversed letter order,
ending in a register seed with no further register link. At the
root only \(\rho_{\omega_x}\) holds among these predicates.
One may add serial padding and history links outside the register.

\subsection*{A final rather than a persistent observation}

Replace the old observer by an output role \(O_*\).
On \(X\) its value is the disjunction of the existential \(b\)-step
test for a nonaccepting control state and the existential \(b\)-step
test for a live joining point. On other instructions it is zero.
Introduce a terminal role \(T_*\) with bit one just on \(X\).
On \(X\) reset the finite control unconditionally to the inactive
state, giving bit one exactly to \(C_{\off}\), and clear all path
and separate joining worlds. On \(Y\) and on the intervening
letters use exactly the control of the preceding construction.
In particular the inactive state records an incomplete test until
a new \(Y\). The output is read from the bits \emph{before} this
reset. On a complete control graph initialized at inactivity, an
\(X\) not closing a legal test therefore gives one at \(O_*\).
An earlier successful test cannot erase this error check.

\subsection*{Making decoded instructions exact}

Use the fixed binary code of Corollary~\ref{co:singlemix}, now
on the fixed alphabet of pieces. Write \(h=3B-1\).
At the history roles \(A_{1,e}\) put the constant one just when
the current bit equals \(e\), without an observer gate. At
\(A_{j,e}\), \(2\le j\le h\), use
\(\langle A_{j-1,e}\rangle_b p\).
Require an extra ground condition in the definition
of \emph{each} old nonidle role, including register, control and
output roles:
\[
    \Delta=
       \bigwedge_{\substack{1\le j\le h\\e\in\{0,1\}}}
       \langle A_{j,e}\rangle_b\langle A_{j-1,e}\rangle_b
                   \cdots\langle A_{1,e}\rangle_b\top .
\]
Use the resulting qualified roles in every old test. A failed
qualification gives zero. History and idle roles themselves are
unchanged. After \(h\) warm-up bits every qualified world now
executes exactly the selected instruction. A matching chain exists
for each bit and neither value can be spuriously reported. All
operations remain positive. On a chosen graph one can provide all
the required history chains and initialize them with a common
binary prehistory. They then decode exactly from the very first
tick. Only filtered \(b\)-step links are added, so none of the
path or register observations change. For seriality the first
history worlds may have loops.

The last \(h\) bits of a correctly encoded test ending on the
second bit of the last block can be prescribed as a string
\(\beta_x\) depending only on the chosen initial pieces. Indeed,
they lie in the last records of these pieces, the terminal record
and the beginning of a fixed dummy block. There are at least four
initial pieces. For a history role of level \(j\), its value after
these bits is independent of the starting valuation, since its
predecessor chain ends at a constant after \(j\) updates.
Let \(K_x\) be the ground formula for these final history bits.
Explicitly one may apply the \(h\) updates for \(\beta_x\) to
\(\bot\) and restrict the result to the union of the history
roles.

\subsection*{The target and the two directions}

Take the ground target
\[
             H_x=T_*\lor C_{\off}\lor \rho_{\omega_x}\lor K_x .
\]
Here \(T_*\) denotes the terminal role and \(C_{\off}\) the inactive
role, both including qualification. On a successful final \(X\)
this prescribes every bit. In particular it requires zero on
\(O_*\), on all path worlds and on every unused role.

If the machine accepts, encode a matching test for its intended
initial pieces, with the necessary warm-up. It gives \(H_x\)
uniformly by Lemma~\ref{le:firstmark}, exact decoding, the control
reset and the register recursion. In the divergent case use a
common prefix longer than the given finite frame size instead.
These words do not depend on the input valuation.

Conversely, test an arbitrary proposed word on a finite diagnostic
graph. Use exact histories with a fixed prehistory, one world of
each control state with all the prescribed control links, a
terminal world, the register chain for \(\omega_x\), and an output
world linked to every control state and to the desired joining
points. All these components have the required qualifications
and ground labels. Initialize the control at inactivity and the
terminal bit at zero. The empty word already fails. If the decoded
last instruction is not \(X\), the terminal bit fails. At \(X\),
unless the word ends in a complete legal test, the control forces
the forbidden output one. For a legal test with the wrong initial
list, the root of the register chain disagrees with \(H_x\).
Thus the only remaining possibility is a test with precisely
the prescribed input. This argument only needs one valuation
to refute a purported equality of operations.

For a nonaccepting computation any such list is a nonmatch.
For the particular word under consideration attach a joining
witness from Lemma~\ref{le:no-conflict}. This makes \(O_*\) one.
The choice of this additional component does not affect the
decoder or the register. If the computation rejects, the finite
family of joining witnesses for a bounded common prefix can be
attached all at once, giving a \emph{single} finite diagnostic
graph defeating every word. The three outcomes therefore have
exactly the classification proved in Theorem~\ref{th:mixed},
now with both generators fixed. All roles, schedules and the
binary window are independent of \(x\). Only the ground target
changes.
\end{proof}

\begin{corollary}[Bounded occurrences for a fixed target]\label{co:bounded}
For the fixed target \(\top\), the classifications in
Theorem~\ref{th:mixed} and Corollary~\ref{co:singlemix} still hold
with a constant bound on the number of occurrences of \(p\),
depending only on the two prescribed depths. One ground predicate
in a fixed pair of formula templates suffices to carry the input.
\end{corollary}

\begin{proof}
Use the fixed alphabet, schedules and register of
Theorem~\ref{th:fixedpair}, but return to the persistent observer
and gated history of Theorem~\ref{th:mixed}. No qualification is
needed. The register uses the ordinary roles, without \(\Delta\).
Write \(\omega_x^- \) for \(\omega_x\) with the final \(X\) deleted.
The bit on the register immediately before \(X\) in an exact
well-formed test is \(\rho_{\omega^-}\) for its actual input
suffix. Add the following disjunct to the observer's alternatives
on \(X\), retaining the compulsory observer predecessor:
\[
                 \langle R\land\neg\rho_{\omega_x^-}\rangle_b p .
\]
This disjunct permits a test using a different input to leave the
observer live. On a correct input it is false on every frame,
since the preceding register predicate is exactly the one excluded
by the ground test. Missing history signals can only decrease the
register bits. The monotone upper-bound argument is therefore
unchanged.

For witnesses in the converse direction a single finite graph
can excuse \emph{every} incorrect input suffix at once. Let
\(v=\omega_x^-\). Take a finite deterministic automaton recognizing
\(\Sigma_s^*\setminus\{\operatorname{rev}(v)\}\), for example the
prefix automaton of the forbidden word with a mismatch sink.
Realize each letter transition by a vertex carrying that letter's
register role. From a transition vertex link to the transitions
out of its destination, and link to a seed when its destination
is accepting. Give the observer links to all first transitions
out of the initial state. All links use the indicated length \(b\).
For a nonempty string \(w\), an initial transition vertex satisfies
\(\rho_w\) for some choice of first transition exactly when the
automaton accepts \(\operatorname{rev}(w)\). No such vertex satisfies
\(\rho_v\). The tested suffixes are nonempty because they include
\(J\). Auxiliary history links do not lead to register endpoints
under the designated tests.

The graph therefore supplies the new disjunct on every legal
test with a wrong input. Illegal tests are handled by the finite
control, and legal tests with the right input have exactly the
same comparison as in Theorem~\ref{th:fixedpair}. The history
clears all active roles after the observers die, including the
register roles. This proves the claimed classifications for killing.
Conjugate to target \(\top\). The only expression growing with
\(x\) is the ground predicate, so the number of argument occurrences
is bounded even in fully expanded formula trees.
\end{proof}

\begin{corollary}[One kind of modality with a fixed basis]\label{co:fixedbox}
Theorem~\ref{th:fixedpair} holds if argument occurrences must be
under boxes only. It also holds with diamonds only. As always these
restrictions leave ground tests free.
\end{corollary}
\begin{proof}
Use nonempty universal tests in place of each existential link
reading the argument. For a path of several steps use such a
test at each step. The path jumps in \eqref{eq:read} already have
this form. For \eqref{eq:join} keep the disjunction over
\(\lambda\), taking the nonempty universal version of both
paths inside each disjunct. The new join implies the old join.
On each individual realizing path of Lemma~\ref{le:no-conflict}
use exactly one eligible continuation, so the join is still true.
In the control and output rules test individual control roles
separately before disjoining. For links of length \(b\) one may
use a common idle chain of length \(b-1\) at each source, with
all its intended endpoints as children of its last vertex.
For different link lengths or purposes use separately named
idle roles. This avoids any universal requirement on a branch
with the wrong set of destinations.

Use the same change in the recursion for \(\rho\) and its
register update. The recursion remains exact and a chain still
separates one suffix from every other one. For the history
qualification require all the indicated nonempty universal
chains down to level one, in the same order as in \(\Delta\).
A matching request now holds at every qualified old world and
a wrong request cannot hold after warm-up. Realize the designated
chains with one node per history role, and compute \(K_x\) with
the modified updates. Thus successful comparisons on arbitrary
frames still give the modified target: the register and history
values are exact, and both a spurious control state and a spurious
joining success are impossible.

Finally, instead of giving one output all the joining witnesses,
use a separate copy of the diagnostic graph for each individual
witness, with just that joining point accessible from its output.
One additional copy for testing control and the register may
always be included. On every copy the control and history are
exact. Each individual failure is detected in at least one
component. In the rejecting case finitely many copies suffice
for all words, so their disjoint union is the required single
counterframe. Using separate output worlds here is legitimate
because the test is equality to a ground target, with no
persistent observer. Complementing the target and conjugating
the operations gives the diamond version.
\end{proof}

\section{Open questions}

\subhead{Question 1 (Fixed generator)}
Fix a unary formula \(f(p)\). Suppose that the transient lengths
\(\nu_F(f)\) are uniformly bounded over finite frames, but the
cycle lengths are unbounded. Given a unary formula \(h(p)\), is it
decidable whether \(h\equiv_{\K} f^n\) for some \(n\geq 0\)?

Proposition~\ref{pr:kernel} treats unbounded transient lengths.
If both lengths are bounded, a common multiple of the possible
periods gives a repetition after the common transient bound on
every finite frame, hence over \(\K\). The powers then form a finite list.

\subhead{Question 2 (Number of occurrences)}
Fix \(0\le a<b\) and allow occurrences of \(p\) only at depths
\(a\) and \(b\). For target \(\top\), what is the least \(k\) for which \(\mem\) is
\(\sv\)-complete on formulas with at most \(k\) occurrences of \(p\)?
Is it also the least \(k\) for which \(\fin\) is \(\pv\)-complete?

Theorem~\ref{th:bounded} gives finite upper bounds for both minima.
Theorem~\ref{th:main} rules out a single occurrence. Even the case
of one occurrence at each of depths zero and one is of interest.
Ground subformulas may have arbitrary depth throughout.

In the following questions the target is \(\top\), the two generators
are positive and unary, and ground tests are unrestricted.

\subhead{Question 3 (Two diamonds)}
Suppose each generator contains exactly one occurrence of \(p\),
under a single diamond. Is it decidable whether every finite frame
admits a word that defines \(\top\) on that frame?

Each generator preserves binary unions by induction along the
unique branch containing \(p\). Theorem~\ref{th:union} settles the
case where both generators also preserve truth. The issue is what
happens when one or both can fail to preserve truth.

\subhead{Question 4 (A box and a diamond)}
Is framewise membership decidable if one generator reads
its sole occurrence of \(p\) under a single box and the other under
a single diamond?

Corollary~\ref{co:orientation} settles the case of two boxes.
Its lower bound for diamonds allows several occurrences, so it
does not settle either single-occurrence question.

\subhead{Question 5 (Two prescribed depths)}
Fix \(0\le a<b\). Allow one generator to use both depths and the
other to use only depth \(b\). What is the least bound on the number
of occurrences per generator that yields \(\sv\)-completeness for
uniform membership? What is the corresponding bound for
\(\pv\)-completeness of framewise membership?

Corollary~\ref{co:bounded} gives finite bounds depending on \(a,b\).
For uniform membership, the first case beyond the regular-language
construction has one occurrence at each depth in the first generator
and just one occurrence at depth \(b\) in the second.

\clearpage
\phantomsection

\end{document}